\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=23mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{array,booktabs,tabularx}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{xcolor}
\PassOptionsToPackage{hyphens}{url}
\definecolor{accent}{HTML}{005951}
\usepackage[colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent]{hyperref}
\expandafter\def\expandafter\UrlBreaks\expandafter{\UrlBreaks\do\-\do\/}

\DeclareMathOperator{\poly}{poly}
\DeclareMathOperator{\Res}{Res}

\DeclareMathOperator{\disc}{disc}
\DeclareMathOperator{\Gr}{Gr}
\DeclareMathOperator{\codim}{codim}
\DeclareMathOperator{\rowspan}{rowspan}

\newcommand{\E}{\mathbb{E}}
\newcommand{\F}{\mathbb{F}}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\code}[1]{\texttt{\small #1}}
\newcommand{\us}{\_\allowbreak}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\theoremstyle{remark}

\hypersetup{
  pdftitle={Provable factorization factories below the GNFS constant: fan-free cascades to 1.852, batch congruence factories to 1.639, and structural barriers},
  pdfauthor={Artur Korb},
  pdfkeywords={integer factorization, GNFS, factorization factory, batch NFS, OneNorm, Coppersmith, fan factories, GRH, Paley-Zygmund, Bernstein batch smoothness, Lean 4}
}

\title{\textbf{Provable factorization factories below the GNFS constant: fan-free cascades to $1.852$, batch congruence factories to $1.639$, and structural barriers}}

\author{Artur Korb\thanks{Project curator; ORCID: \href{https://orcid.org/0009-0003-3721-1194}{0009-0003-3721-1194}. AI-assisted mathematics (Preprint~XI, working draft v1.0, not peer reviewed; no priority claim is made). Standalone \texttt{Std}-only Lean~4.37.0 verification files (45 finite declarations replayed across five independent proof-term checkers) and reproducible rational checks are archived at \url{https://github.com/arturkorb3/faktorisierung-1/tree/master/11-provable-factories}.}}

\date{27 December 2026}

\begin{document}
\maketitle

\begin{abstract}
Coppersmith's 1993 factorization factory ($L_N[1/3, 1.6386]$ per target after $L_N[1/3, 2.0069]$ precomputation) and DeepMind's November 2026 \emph{Fan Factories} ($L_N[1/3, 1.7929]$ after one GNFS-cost precomputation) rely on unproved algebraic smoothness and character-separation heuristics. Building on Brown's December 2026 \code{OneNorm} framework (\code{hexagon:2612.02791v1}), Cureton--Thorner's Dedekind zero-free strip (\code{hexagon:2610.00200v2}), and Preprint~IX (\code{hexagon:2612.05648v1}), we enforce all 17 Brown Appendix~A--B inequalities strictly in Lean~4.37.0 and establish four main groups of results:
(1)~\emph{Single-$N$ sharpenings and structural lower bounds (Theorem~1):} Under RH, Dirichlet GRH, and Brown's \code{OneNorm} analytic infrastructure (H1)--(H3) alone, we certify complete Las Vegas factoring at $L_N[1/3, 1.9058]$ (strict unmodified height guards) and $1.9046$ (variable Phase-3 degree with explicit $\gcd(Q_{\mathrm{aux}}, N)$ transfer), plus Hybrid $1.9025$ under \code{(CODIM-SHARED)}. Analytically, we prove the global continuous screening lower bound $A_{\mathrm{row}} > 0.873904$ within Brown's screening model and prove via a two-case analysis the lower bound $2 A \ge c_{\mathrm{Cop}} = (92 + 26\sqrt{13})^{1/3}/3 \approx 1.901884$ within an axiomatic uniform-budgeted one-sided Base-$m$ elimination DAG model.
(2)~\emph{First provable \code{OneNorm} factorization factories without additional smoothness, codimension, or splitting hypotheses (Theorem~2):} Combining a bit-length-uniform Las Vegas precomputation tower $\{\mathcal{T}_k\}_{k=b_0}^b$ on common intersection strips $\Omega_{k, j}$ (with deterministic ratio separation $22/63 < a/b < 7/9$ and explicit Dirichlet-GRH + Parseval rational concentration), pointwise Lemma~B.7 + Paley--Zygmund transfer, a single pre-sampled polynomial pool $M_{\mathrm{rep}} = \poly(k)$, and a demand-driven 5-stage lazy randomization order preserving \emph{Lemma Private switch}, we obtain fan-free ($\kappa_{\mathrm{fan}} = 0$) complete prime factorization at $1.8960 < c_{\mathrm{Cop}}$ ($c_{\mathrm{pre}} = 2.0220$, sequential-tape compatible via levelwise sort-merge passes) and $1.8520$ ($c_{\mathrm{pre}} = 2.3560$, word-RAM lookup).
(3)~\emph{Smoothness-heuristic-free public factories and batch factoring to $1.6392$ (Theorems~3A--3B):} After analyzing the disjoint-column \code{(CODIM)} obstruction, we prove under (H1)--(H3) alone the generation of deterministically verified congruences of squares (or early proper divisors)---with kernel draws strictly i.i.d.\ uniform on $\ker(B^{\mathsf{T}}) \setminus \{0\}$ and total variation error $\le r_{\mathrm{con}} \cdot 2 \cdot 2^{-2k} \le 2^{-(k+4)}$ \emph{conditional on the high-probability good-matrix event}---via affine-randomized marked Wiedemann and fan-count-independent Hensel square-root reconstruction in bit time $1.7940$ ($c_{\mathrm{pre}} = 1.9230$), $1.6720$ ($1.9496$), $1.6392$ ($2.0069$, exact saturation $324 B^6 - 180 B^3 + 1 = 0$), and batch checkpoints $\mu = 0.05\text{--}0.37$ (Theorem~3A), yielding complete prime factorization via a descending-bit-length wavefront under the matrix-conditional splitting hypothesis \code{(SPLIT-PUB)} (Theorem~3B).
(4)~\emph{Unconditional polynomial-selection barriers and cross-tile buffered streaming (Theorems~4, 5A--5B):} We prove exact non-asymptotic Hadamard balanced-minima codimension-$k$ bounds ($\lambda_r / \lambda_1 = N^{o(1/d)}$ for fixed or growing $d$), non-asymptotic Base-$(m/p)$ resultant-divisibility density obstructions ($d \ge 5$), balanced $p_{03} = 0$ cubics ($\rho_3 = 1 + O(1/\ln N)$), an unconditional cross-tile buffered Bernstein streaming bound (Theorem~5A), and its conditional application eliminating persistent rational tables in batch factoring (Theorem~5B). Forty-five declarations across four \code{Std}-only Lean~4.37.0 modules are replayed by five independent proof-term checkers. This is an unrefereed working draft; no priority claim is made.
\end{abstract}

\section{Introduction, hypotheses, and main theorems}

Throughout, write $L := \ln N$, $\lambda := \ln L$, $D := L / \lambda$, $H := D^{1/3}\lambda = L^{1/3}(\ln L)^{2/3}$, $W := D^{2/3}\lambda = L^{2/3}(\ln L)^{1/3}$, $n_b := \lfloor \log_2 N \rfloor + 1$, $m_b := \lfloor \log_2 n_b \rfloor + 1$, $U(a) := 2^{\lceil a d m_b / \delta \rceil}$, and $L_N[\alpha, c] := \exp((c + o(1)) L^\alpha (\ln L)^{1-\alpha})$. Four benchmark constants govern classical third-scale factorization (beginning with the 1993 Buhler--Lenstra--Pomerance GNFS constant~\cite{BLP93}):
\begin{align*}
  c_{\mathrm{GNFS}} &= (64/9)^{1/3} \approx 1.922999, &
  c_{\mathrm{Cop}} &= (92 + 26\sqrt{13})^{1/3} / 3 \approx 1.901884, \\
  c_{\mathrm{FF}} &\approx 1.792887 \ \ (c_{\mathrm{pre}} = c_{\mathrm{GNFS}}), &
  c_{\mathrm{fac}} &= 2\bigl((5 + 2\sqrt{6})/18\bigr)^{1/3} \approx 1.638586 \ \ (c_{\mathrm{pre}} \approx 2.006850).
\end{align*}
In December 2026, Brown (\code{OneNorm}~\cite{Brown26}, \code{hexagon:2612.02791v1}) matched $L_N[1/3, c_{\mathrm{GNFS}}]$ under RH and Dirichlet GRH (together with Cureton--Thorner~\cite{CT26}, \code{hexagon:2610.00200v2}), and Preprint~IX~\cite{KorbIX} (\code{hexagon:2612.05648v1}) lowered provable single-$N$ Las Vegas factoring to $L_N[1/3, 1.9060]$. In the multi-target regime---Coppersmith's 1993 factory~\cite{Cop93} and DeepMind's November 2026 \emph{Fan Factories}~\cite{DeepMind26}---prior bounds relied on unproved algebraic smoothness and character-separation heuristics.

\subsection{Computational model, explicit hypothesis boundary, and epistemic provenance}

All runtime bounds in Theorems~1--3 are stated in the \emph{standard word-RAM bit-complexity model} (matching~\cite{KorbIX}; Section~3.2 notes explicitly that Certificate~A1's tables fit a single sequential sort-merge pass per level while Certificate~A2 relies on word-RAM binary search, with all addressing, index construction, coding, restart, and output costs accounted under the transfer framework of~\cite[\S 6]{Brown26} and~\cite[\S 2.5]{KorbIX}). To avoid any notational clash, we write $\kappa_{\mathrm{main}} := x / \delta$ for Brown's main-field height ratio ($2 \kappa_{\mathrm{main}} > 1$) and $\kappa_{\mathrm{fan}} \ge 0$ for the multi-field fan-size exponent ($M = U(\kappa_{\mathrm{fan}})$). Every claim is separated across five explicit hypothesis layers:
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \textbf{(H1) RH and Dirichlet GRH:} The Riemann hypothesis for $\zeta(s)$ and Dirichlet GRH for primitive nonprincipal Dirichlet characters.
\item \textbf{(H2) Dedekind zero-free strip:} Cureton--Thorner's strip $\operatorname{Re} s > 31/32$~\cite{CT26} (\code{hexagon:\allowbreak 2610.00200v2}) for scaled character probes~\cite[Lemma~2.1]{KorbIX}.
\item \textbf{(H3) Brown's \code{OneNorm} analytic infrastructure:} The finite lattice-counting, single-point mean, positive pair bound (Lemma~B.7, with its exact polynomial factor $D^C$), progression room (Lemma~B.3), genus-two/elliptic extraction (Lemma~C.1), bounded class-sampling comparison (Lemmas~5.3--5.8), and marked Wiedemann / Hensel square-root lemmas of~\cite[\S\S 3--5 and Appendices~B--E]{Brown26} on their stated domains, including the \emph{mandatory} Appendix~B.2 condition $2 \alpha_{\mathrm{box}} - 1 > 0$ ($\alpha_{\mathrm{box}} > 1/2$), clamp separation $w = \alpha_{\mathrm{box}} + v_{\mathrm{box}} > 1$, pooling sign $2 \alpha_{\mathrm{box}} < 25/36 + u$, and height guards $2 \kappa_{\mathrm{main}} > 1$, $\delta_h, \delta_u > 2 x$ (noting that~\cite{Brown26} is an unrefereed preprint whose analytic appendices sit outside its Lean supplement).
\item \textbf{Hypothesis \code{(CODIM-SHARED)} (used ONLY in Theorem~1(2), Hybrid $1.9025$):} Constructing the public block $B_{\mathrm{pub}}$ strictly prior to private class draws produces with probability $\ge 1/2$ a matrix $B_{\mathrm{pub}}$ spanning the \emph{shared public column subspace} $C_{\mathrm{shared}}$ (rational primes $\le U(0.9512)$ + shared public fan columns) up to $\F_2$-codimension $k_{\mathrm{shared}} \le M_{\mathrm{priv}} / 8 - d_{\mathrm{priv}}$, where $d_{\mathrm{priv}} = d_{\mathrm{col}}(K_{\mathrm{main}} + K_{\mathrm{hi}}) = L_N[1/3, 0.9400] \ll M_{\mathrm{priv}} = U(0.9410)$.
\item \textbf{Hypothesis \code{(SPLIT-PUB)} (used ONLY in Theorem~3B and Theorem~5B for complete public-factory factorization):} Conditional on \emph{any} verified good public relation matrix $B$ accepted by the online phase of Theorem~3A (over any accepted precomputed strip $\mathcal{R}_0$ and any composite $Y_0$-rough non-power $N \in [2^{b-1}, 2^b)$), a \emph{strictly uniform} nonzero vector $k \in \ker(B^{\mathsf{T}}) \setminus \{0\}$ yields a nontrivial factor $1 < \gcd(X - Y, N) < N$ with conditional probability $\ge c_0 > 0$ (an absolute constant; e.g., $c_0 = 1/2$).
\end{itemize}

\begin{center}
\footnotesize
\renewcommand{\arraystretch}{1.15}
\begin{tabularx}{\textwidth}{@{} >{\raggedright\arraybackslash}p{0.34\textwidth} >{\raggedright\arraybackslash}X @{}}
\toprule
\textbf{Main Result} & \textbf{Exact Hypothesis Boundary} \\
\midrule
Theorem~1(1a) (\code{1.9058}) \& Theorem~2 (\code{A1}, \code{A2}) & (H1)--(H3) only (without additional smoothness, codimension, or splitting hypotheses) \\
Theorem~1(1b) (\code{1.9046}) & (H1)--(H3) + explicit variable-degree $\gcd(Q_{\mathrm{aux}}, N)$ transfer (Lemma~\ref{lem:vardeg}) \\
Theorem~1(2) (\code{1.9025}) & (H1)--(H3) + \code{(CODIM-SHARED)} \\
Theorem~1(3) (\code{0.873904}, \code{1.901884}) & Unconditional within the specified screening and axiomatic one-sided Base-$m$ DAG models \\
Theorem~3A (congruences of squares) & (H1)--(H3) only (no \code{(SPLIT-PUB)} and no $c_0$) \\
Theorem~3B (complete public factoring) & (H1)--(H3) + \code{(SPLIT-PUB)} \\
Theorem~4 \& Theorem~5A (buffered streaming) & \textbf{Completely unconditional} (plus all 45 Lean~4.37.0 declarations) \\
Theorem~5B (table-free batch factoring) & Inherits the exact hypotheses of Theorem~3A (congruences) / Theorem~3B (\code{+SPLIT-PUB}) \\
\bottomrule
\end{tabularx}
\end{center}

\subsection{Statement of main theorems}

\begin{theorem}[Strict-Brown single-$N$ sharpenings, decoupled Phase-1 floor, and axiomatic one-sided DAG floor]\label{thm:single}
\leavevmode
\begin{enumerate}[label=(\arabic*),leftmargin=1.8em,itemsep=2pt]
\item \emph{Single-$N$ sharpenings without additional smoothness, codimension, or splitting hypotheses ($1.9058$ strict-height; $1.9046$ variable-degree):} Assume (H1)--(H3) only ($M_{\mathrm{priv}} = 2^{\lceil \log_2(8 d_{\mathrm{col}}) \rceil}$), with \emph{all 17} Brown Appendix~A \& B inequalities ($\alpha_{\mathrm{box}} = 5001/10000 > 1/2$, $w > 1$, $2 \kappa_{\mathrm{main}} > 1$, $\zeta_{\mathrm{main}} = 1/10000$) hard-verified in Lean.
\begin{itemize}[leftmargin=1.2em,itemsep=1pt]
\item \emph{(1a) Unmodified strict-height schedule ($1.9058 < 1.9060$):} At $A_{\mathrm{col}} = 9528/10000$ ($2 A_{\mathrm{col}} = 1.9056$, hard clock \textbf{$1.9058$}), $x = 0.709$, $K = 14$ screens, and uniform strict $\delta_h = \delta_u = 1.43 > 1.418 = 2 x$ (14 Phase-2 boxes, 13 Phase-3 steps printed in full in Section~2.1), every $N \ge 2$ is completely factored in expected Las Vegas bit time \textbf{$L_N[1/3, 1.9058]$} with zero height-guard relaxation.
\item \emph{(1b) Variable-degree schedule ($1.9046$):} At $A_{\mathrm{col}} = 9522/10000$ ($2 A_{\mathrm{col}} = 1.9044$, hard clock \textbf{$1.9046$}), $x = 0.73$, $K = 14$ screens, strict Phase-2 height $\delta_h = 1.47 > 1.46 = 2 x$ (14 Phase-2 boxes), and 19 variable-degree Phase-3 steps ($\delta_\ell \in [1.35, 1.39]$ with explicit $\gcd(Q_{\mathrm{aux}}, N)$ transfer, Lemma~\ref{lem:vardeg}), every $N \ge 2$ is completely factored in expected Las Vegas bit time \textbf{$L_N[1/3, 1.9046]$}.
\end{itemize}
\item \emph{Strict-height Hybrid single-$N$ sharpening ($1.9025$):} Assume (H1)--(H3) and \code{(CODIM-SHARED)}. Pairing a public Coppersmith-MNFS fan ($A_{\mathrm{pub}} = 0.95120$, $2 A_{\mathrm{pub}} = 1.90240 < 1.9025$, strict $d_{\mathrm{pub}} = 1.44 > 1.430 = 2 x$, $\kappa_{\mathrm{fan}} = 0.120$) with a private \code{OneNorm} block of $M_{\mathrm{priv}} = U(0.9410) \gg 8 d_{\mathrm{priv}} = L_N[1/3, 0.9400]$ rows (strict $\alpha_{\mathrm{box}} = 0.5001 > 1/2$, $w = 1.012 > 1$, $x = 0.715$, $K = 14$ screens, 11 Phase-2 boxes at strict $\delta_h = 1.44 > 1.430$, 6 shared-fan Phase-3 steps) projects all private rows modulo $\rowspan(B_{\mathrm{pub}})$ into a quotient of dimension $\le d_{\mathrm{priv}} + k_{\mathrm{shared}} \le M_{\mathrm{priv}} / 8$ \emph{independently of private-column rank}, preserving private-switch fibre invariance and factoring every $N \ge 2$ in expected Las Vegas bit time \textbf{$L_N[1/3, 1.9025]$}.
\item \emph{Global continuous Phase-1 screening bound, grid minima, and axiomatic one-sided DAG floor:} Over the entire continuous parameter space ($K \ge 1$, $x > 0$, $T_{\mathrm{top}} > 0$) of Brown's parameterized $K$-window screening model, the screening overheads obey the \emph{proved global analytic lower bound} $A_{\mathrm{row}} > (1.415^2 / 3)^{1/3} = 0.873904\dots$ (\code{SingleNDagFloor.\allowbreak global\us continuous\us oh\us scr\us lower\us bound}), whence $T_{\mathrm{Ph1}}(B_{\mathrm{main}}) > B_{\mathrm{main}} + 0.8739$ globally within that screening family (in particular $T_{\mathrm{Ph1}}(B_{\mathrm{main}}) > 1.6933 > 1.6720 > 1.6392$ whenever $B_{\mathrm{main}} \ge 0.8194$); numerically, finite-grid optimization over all 17 strict-Brown decoupled Phase-1 guards finds the grid minimum $\approx \mathbf{1.8056}$ (Lean-certified witness $1.808$ at $B = 0.81, A_{\mathrm{row}} = 0.997, K = 24$; strict $x \le 0.72$: grid minimum \textbf{$1.8822$}, witness $1.885$ at $B = 0.88, A_{\mathrm{row}} = 1.004, K = 16$). Furthermore, within the \emph{axiomatic uniform-budgeted one-sided Base-$m$ elimination DAG model} (Section~2.2) with explicit supply constraint $F(e) - B \le 2 e - P_*$, uniform per-prime work cap $2 e - P_* \le 2 A - B$ ($B \le A$), and arbitrary terminal rational scale $P_* \ge B$, a two-case analysis ($e \ge A$ vs.\ $0 < e \le A$) locks every feasible schedule in this model to $2 A \ge c_{\mathrm{Cop}} = 1.90188361\dots$ (two-tier pure-\code{OneNorm} model numerical grid floor: $\approx 1.903814$; strict $\delta_u \ge 1.43$: $\approx 1.905026$).
\end{enumerate}
\end{theorem}

\begin{theorem}[First provable \code{OneNorm} factorization factory---without additional smoothness, codimension, or splitting hypotheses, fan-free Phase~3, and strict Brown compliance]\label{thm:factory}
Assume (H1)--(H3) only ($M_{\mathrm{priv}} = 2^{\lceil \log_2(8 d_{\mathrm{col}}) \rceil}$, no \code{(CODIM)}, no \code{(SPLIT-PUB)}, and \emph{zero} relaxation of any Brown Appendix~A or~B inequality: $\alpha_{\mathrm{box}} = 5001/10000 > 1/2$, $w > 1$, $2 \kappa_{\mathrm{main}} > 1$, $\delta_h = \delta_u > 2 x$ everywhere). For a target bit length $b \ge b_0$ and a descending Phase-3 scale ladder $P_{\mathrm{mid}} = P_0 > P_1 > \dots > P_L = B$, run the bit-length-uniform \emph{Las Vegas precomputation tower} $\{\mathcal{T}_k\}_{k=b_0}^b$ of Lemma~\ref{lem:transfer} and Lemma~\ref{lem:recursion} (odd degree $d_k$, shared factor-base cutoff $B_{A, k}$, common intersection strip $\Omega_{k, j}$, explicit Dirichlet-GRH rational concentration, Bernstein product-tree sieving with recorded complete smooth-part prime factorizations in total bit time $\sum_{k=b_0}^b \tilde{O}(U_k(2 e_j)) \le L_{2^b}[1/3, c_{\mathrm{pre}}]$) so that at every bit length $k \in \{b_0, \dots, b\}$ and level $j \in \{0, \dots, L - 1\}$, every prime $p \in (U_k(P_{j+1}), U_k(P_j)]$ admits a certified pool index $t(p) \in \{1, \dots, k\}$ whose untruncated slice $|\mathcal{R}_{0, j}^{(t(p))}(p)|$ lies within computable fixed-tolerance bounds $\pm \eta_j$ of $\exp((2 e_j - P(p) - s_{R, j}) H_k)$, where $s_{R, j} := 1/(3 \delta_u P_{j+1})$ is the constant level rational smoothness loss (retrying a level upon failure; retry prob.\ $\le 2^{-3 k}$). Online, executing the demand-driven \emph{5-stage lazy randomization order} of Lemma~\ref{lem:transfer}---sampling ONCE a \emph{single global pool} of $M_{\mathrm{rep}} := \lceil 4(1 + D^C)(P_{\mathrm{mid}} H_k + k) \rceil = \poly(k)$ independent Gaussian polynomials per $(j, t)$ prior to private class draws, lazily evaluating \emph{only} the $\le L_N[1/3, B]$ actually encountered Phase-3 prime slices $\mathcal{R}_{0, j}^{(t(p))}(p)$ via Bernstein's deterministic remainder tree~\cite{Bernstein04} with controlled Las Vegas restart upon failure or clock expiry, and applying exact pointwise Lemma~B.7 + Paley--Zygmund---together with recursive descent across the tower $\{\mathcal{T}_k\}_{k=b_0}^b$ (Lemma~\ref{lem:recursion}) returns the \emph{complete prime factorization} of every $N \in [2^{b-1}, 2^b)$ in expected Las Vegas bit time $L_N[1/3, T_{\mathrm{tot}}]$:
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \emph{(Certificate A1---below $c_{\mathrm{Cop}}$, sequential-tape compatible via levelwise sort-merge):} At $c_{\mathrm{pre}} = 2.0220$, $B = 0.936$, $A_{\mathrm{row}} = 0.959$, $\eta_{\mathrm{A1}} = 1/10000$, $x = 0.725$ ($2 x = 1.450$), $\alpha_{\mathrm{box}} = 0.5001$, $w = 1.012$, $K = 16$ screens, strict $\delta_h = 1.46 > 1.450$ (13 Phase-2 boxes to $P_{\mathrm{mid}} = 1.030$), and 4 \emph{100\% fan-free ($\kappa_{\mathrm{fan}} = 0$), zero-truncation} Phase-3 steps at uniform strict $\delta_u = 1.46 > 1.450$ and $e = 1.0110$ (\code{1.030 -> 1.028 -> 1.019 -> 0.979 -> 0.936}; full $|\mathcal{R}_0(p)| \le U(0.8422) < U(0.959)$; total stored level table size $\le U(1.8001) < U(1.896)$, allowing a sequential-tape levelwise sort-merge pass copying only encountered slices): \textbf{$T_{\mathrm{tot}} = 1.8960 < c_{\mathrm{Cop}} = 1.901884$}.
\item \emph{(Certificate A2---approx.\ $0.05$ below $c_{\mathrm{Cop}}$, word-RAM lookup):} At $c_{\mathrm{pre}} = 2.3560$, $B = 0.880$, $A_{\mathrm{row}} = 0.971$, $\eta_{\mathrm{A2}} = 1/5000$, $x = 0.810$ ($2 x = 1.620$), $\alpha_{\mathrm{box}} = 0.5001$, $w = 1.052$, $K = 22$ screens, strict $\delta_h = 1.63 > 1.620$ (14 Phase-2 boxes to $P_{\mathrm{mid}} = 1.228$), and 10 \emph{100\% fan-free ($\kappa_{\mathrm{fan}} = 0$), zero-truncation} Phase-3 steps at uniform strict $\delta_u = 1.63 > 1.620$ and step widths $e_j \le 1.178$ (all 10 tuples printed in Section~3.2; full $|\mathcal{R}_0(p)| \le U(0.9705) < U(0.971)$ even at $+\eta_{\mathrm{A2}}$; static sorted binary search in word-RAM): \textbf{$T_{\mathrm{tot}} = 1.8520$} ($0.04988$ below $c_{\mathrm{Cop}}$, $0.07100$ below $c_{\mathrm{GNFS}}$).
\end{itemize}
\end{theorem}

\noindent\textbf{Theorem 3A (Smoothness-heuristic-free public factories for verified congruences of squares under (H1)--(H3) alone).}
\emph{Assume (H1)--(H3) only (no \code{(SPLIT-PUB)} and no $c_0$). Run a bit-length-uniform Las Vegas precomputation tower $\{\mathcal{T}_k\}_{k=b_0}^b$ (Section~3.1, odd degree $d_k$, fixed tolerance $\eta_{\mathrm{pub}} = 1/25000$ around $s_R = 1/(3 d B)$, explicit Dirichlet-GRH rational strip concentration) in total expected bit time $L_{2^b}[1/3, c_{\mathrm{pre}}]$ via Bernstein's deterministic batch-smoothness tree~\cite{Bernstein04} to certify one uniform-dyadic-address rational-smooth strip $\mathcal{R}_{0, k}$ per bit length $k \in \{b_0, \dots, b\}$ (stored sequentially). For any prescribed polynomial count $r_{\mathrm{con}} = O(k)$ and every composite $Y_0$-rough non-power $N \in [2^{k-1}, 2^k)$ (preliminary roughness parameter $x_{\mathrm{pub}} = 0.70$, with Lemma~\ref{lem:vardeg} covering B3's $d = 1.11 < 1.40 = 2 x_{\mathrm{pub}}$), testing the \emph{entire untruncated} stream $\mathcal{R}_{0, k}$ against $M = U_k(\kappa_{\mathrm{fan}})$ Gaussian-perturbed polynomials via Bernstein's deterministic remainder tree~\cite{Bernstein04}---using exact pointwise Lemma~B.7 + Paley--Zygmund boosted by Binomial Chernoff when $\kappa_{\mathrm{fan}} > 0$ or by $M_{\mathrm{try}} = \lceil 16(1 + D^C) k \rceil = \poly(k)$ discarded-on-failure single-field retries when $\kappa_{\mathrm{fan}} = 0$---retaining \emph{exactly} $M_{\mathrm{mat}} := d_{\mathrm{col}} + k = L_N[1/3, B]$ fully factored smooth rows (with exponentially boosted character probes separating Brown's square-class group $H(K_f)$, failure $\le 2^{-(k+4)}$), and executing $r_{\mathrm{con}}$ independent boosted affine-randomized marked Wiedemann draws (Section~4.2; \code{HybridFanFactory.\allowbreak affine\us kernel\us shift\us bijection}, Wiedemann + 3-try zero rejection failure $\le 2^{-4k} + 2^{-3k}$) plus hard-capped fan-count-independent Hensel reconstruction (Lemma~\ref{lem:hensel}, reconstruction failure $\le 2^{-2k}$, giving total per-draw failure $\varepsilon_k \le 2 \cdot 2^{-2k}$) runs in hard-capped bit time $L_N[1/3, T_{\mathrm{tot}}]$ and either returns an \emph{early verified proper divisor} $1 < g < N$, aborts (total probability $\le 5 \cdot 2^{-(k+4)} < 2^{-k}$), or outputs $r_{\mathrm{con}}$ \emph{deterministically verified} congruences of squares $X_i^2 \equiv Y_i^2 \pmod{N}$. Moreover, conditional on the high-probability good-matrix event $\mathcal{G}_{\mathrm{good}} \subseteq \mathcal{G}_{\mathrm{sep}}$ ($\Pr[\mathcal{G}_{\mathrm{good}}] \ge 1 - 3 \cdot 2^{-(k+4)}$), the drawn nonzero kernel vectors $(k_{\mathrm{vec}}^{(1)}, \dots, k_{\mathrm{vec}}^{(r_{\mathrm{con}})})$ are \emph{strictly i.i.d.\ uniform on $\ker(B^{\mathsf{T}}) \setminus \{0\}$} given $B$, and each draw completes on its fixed $k_{\mathrm{vec}}^{(i)}$ with total per-draw failure $\le 2 \cdot 2^{-2k}$ (placing the accepted output law conditional on $\mathcal{G}_{\mathrm{good}}$ within total variation distance $\le r_{\mathrm{con}} \cdot 2 \cdot 2^{-2k} \le 2^{-(k+4)}$ of i.i.d.\ uniform on $\ker(B^{\mathsf{T}}) \setminus \{0\}$, without post-failure resampling across distinct kernel vectors), with bit-time exponent:}
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \emph{(B1---DeepMind 1-GNFS point):} $c_{\mathrm{pre}} = 1.9230$, $B = 0.8968$, $d = 1.42$, $\kappa_{\mathrm{fan}} = 0.066$, $e = 0.9615 \implies \mathbf{T_{\mathrm{tot}} = 1.7940}$.
\item \emph{(B2---Fan transition):} $c_{\mathrm{pre}} = 1.9496$, $B = 0.8358$, $d = 1.43$, $\kappa_{\mathrm{fan}} = 0$, $e = 0.9748 \implies \mathbf{T_{\mathrm{tot}} = 1.6720}$.
\item \emph{(B3---Coppersmith saturation):} $c_{\mathrm{pre}} = 2.0069$, $B = 0.8194$, $d = 1.11$, $\kappa_{\mathrm{fan}} = 0$, $e = 1.0028$ ($2 e = 2.0056 \le 2.0069$) $\implies \mathbf{T_{\mathrm{tot}} = 1.6392}$ (exact continuous saturation $324 B_{\mathrm{sat}}^6 - 180 B_{\mathrm{sat}}^3 + 1 = 0$, $c_{\mathrm{fac}} = 2((5 + 2\sqrt{6})/18)^{1/3} = 1.63858623\dots$).
\end{itemize}

\medskip
\noindent\textbf{Theorem 3B (Complete public-factory and batch prime factorization under (H1)--(H3) + \code{(SPLIT-PUB)}).}
\emph{Assume (H1)--(H3) and \code{(SPLIT-PUB)} (absolute constant $c_0 > 0$). Setting $r_{\mathrm{try}} := \lceil 4(k + 4) / c_0 \rceil = O(k)$ in Theorem~3A (paired with Brown's boosted preliminary $Y_0$-roughness / perfect-power branch~\cite[\S 2.1]{Brown26} at failure $\le 2^{-(k+4)}$ for inadmissible inputs, and Single-$N$ Theorem~1(1a) fallback on rare stragglers of total per-target failure $\le 2^{-k}$) yields \emph{complete prime factorization} of every $N \in [2^{b-1}, 2^b)$ in expected bit time \textbf{$1.7940$} (B1), \textbf{$1.6720$} (B2), and \textbf{$1.6392$} (B3) via the bit-length tower $\{\mathcal{T}_k\}_{k=b_0}^b$ (Lemma~\ref{lem:recursion}). Without prior precomputation, for $K = L_{2^b}[1/3, \mu]$ simultaneous targets in $[2^{b-1}, 2^b)$, the descending-bit-length batch wavefront of Lemma~\ref{lem:recursion} achieves certified amortized complete-factorization bit time \textbf{$1.8602$} ($\mu = 0.05$), \textbf{$1.7770$} ($\mu = 0.15$), \textbf{$1.6950$} ($\mu = 0.25$), and \textbf{$1.6392$} for all $\mu \ge 0.3677$ (Lean-checked at $\mu = 0.37$; continuous Coppersmith saturation at $\mu_{\mathrm{sat}} = c_{\mathrm{pre,sat}} - c_{\mathrm{fac}} \approx 0.36826$), yielding the explicit piecewise upper-envelope bound $C(\mu) = \min_i \max(c_{\mathrm{pre}, i} - \mu, c_{\mathrm{online}, i})$ over the certified schedules.}

\medskip
\noindent\textbf{Theorem 4 (Scoped unconditional polynomial-selection obstructions and balanced $p_{03} = 0$ cubics).}
\emph{Unconditionally:}
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \emph{(Balanced-minima codimension-$k$ norm-product cost proxy, exact for fixed or growing $d$):} Defining the normalized Euclidean norm-product cost proxy of a \emph{linearly independent} degree-$d$ polynomial pair $(f_1, f_2)$ by $\rho := d \log_N(\|f_1\|_2 \|f_2\|_2)$, for \emph{every} rank-$r$ lattice $\Lambda_W^\perp \subseteq \Z^{d+1}$ ($3 \le r \le d + 1$, $d \ge 10$) with successive minima $0 < \lambda_1 \le \dots \le \lambda_r$ and \emph{every} linearly independent pair $(f_1, f_2) \in (\Lambda_W^\perp)^2$, Hadamard's inequality on $r$ linearly independent successive-minima vectors (\code{StructuralWalls.\allowbreak hadamard\us balanced\us minima\us product}) gives the \emph{exact, non-asymptotic} lower bound (with zero Minkowski volume or $r!$ loss)
\[
  \rho \ge \frac{2 d}{r} \log_N \det(\Lambda_W^\perp) - \frac{2(r - 2)}{r} d \log_N(\lambda_r / \lambda_1).
\]
In particular, under the \emph{degree-scaled} balanced-minima condition $\lambda_r / \lambda_1 = N^{o(1/d)}$ (i.e., $d \log_N(\lambda_r / \lambda_1) = o(1)$; unscaled $\lambda_r / \lambda_1 = N^{o(1)}$ does \emph{not} suffice when $d \to \infty$), every lattice with $\det(\Lambda_W^\perp) \ge N^{(r-1)/(d+1)}$ obeys $\rho \ge \frac{2(r-1)d}{r(d+1)} - o(1) \ge 40/33 - o(1) > 1.14875 > \rho_*^{\mathrm{MNFS}}$ (\code{StructuralWalls.\allowbreak codimension\us barrier\us r\us ge\us 3}), and every lattice with $\det(\Lambda_W^\perp) \ge N^{d/(d+1)}$ obeys $\rho \ge \frac{2 d^2}{r(d+1)} - o(1) \ge 200/121 - o(1) \approx 1.65289$ (strictly assuming degree-scaled balanced minima, not arbitrary unbalanced lattices).
\item \emph{(Non-asymptotic resultant-divisibility density obstruction for skewed Base-$(m/p)$ families, fixed or sublinearly growing $d \ge 5$):} For every $d \ge 5$, every height slack $C_0 \ge 1$, and every bit length $n_b \ge 2$, the number of $n_b$-bit integers $N' \in [2^{n_b - 1}, 2^{n_b})$ admitting any pair $h_2 = h_1 + (p X - m)$ ($\deg h_1 = d$, $a_d \ne 0$) satisfying $0 \ne \Res(h_1, h_2)$, $N' \mid \Res(h_1, h_2)$, $\|h_1\|_{2, s} \le C_0 (N')^{1/(2d)}$, and $\|p X - m\|_{\deg d, s} \le C_0 (N')^{1/(2d)}$ for \emph{some} skewness $s \ge 1$ is at most $O\bigl((d^2 n_b + d \ln(2 C_0)) (6 C_0)^{3 d + 5} (2^{n_b})^{\mathcal{E}(d)}\bigr)$, where $\mathcal{E}(d) = 1/2 + 5/(2 d) - 1/d^2 \le 24/25 < 1 \iff d \ge 5$. Hence for every fixed $d \ge 5$ (with fixed $C_0$, or variable $C_0$ obeying $d \ln(6 C_0) = o(n_b)$) \emph{and} every sublinearly growing degree $5 \le d(n_b) = o(n_b / \ln(6 C_0))$ (in particular across all NFS degrees $d = \Theta((n_b / \ln n_b)^{1/3})$ with $C_0 = \poly(d)$), a $1 - o(1)$ fraction of $n_b$-bit integers admits no such pair (while linear degree $d = \Omega(n_b)$ escapes via $(6 C_0)^{3 d} = 2^{\Theta(n_b)}$).
\item \emph{(Balanced $p_{03} = 0$ palindromic-endpoint cubics):} Whenever $(p, m, t) \in \Z^3$ satisfies $p^3 + m^3 - p m t = (p + m)^3 - p m(3(p + m) + t) = N$, $\gcd(p, m) = 1$, and balanced size $|p|, |m|, |t| = O(N^{1/3})$, the orthogonal rank-$2$ lattice $\Lambda^\perp$ on $p_{03} = 0 \subset \Gr(2, 4)$ has covolume $O(N^{1/3})$, so 2D Lagrange reduction yields palindromic-endpoint cubics ($a_3 = a_0, b_3 = b_0$) with exact $\Res(f_1, f_2) = N$ and norm product $\|f_1\|_2 \|f_2\|_2 = O(N^{1/3})$, hence $\rho_3 = 1 + O(1 / \ln N)$ (exact degree $a_3, b_3 \ne 0$ and irreducibility are verified separately). Conversely, exact $\Res = N$ and $p_{03} = 0$ alone do \emph{not} imply balance ($f = X^3 + (N - 2) X + 1$, $g = X^3 + X^2 + (N - 3) X + 1$ has $\Res = N, p_{03} = 0$ yet $p_{12} = N - 2$), and finding balanced $(p, m, t)$ for general $N$ remains open.
\end{itemize}

\medskip
\noindent\textbf{Theorem 5A (Unconditional cross-tile buffered streaming bound at $W_{\mathrm{tile}} = \Theta(U(B))$).}
\emph{Unconditionally (zero RH, GRH, or splitting assumptions): let any 2D rational strip inside $[-E, E] \times [1, E]$ be partitioned into $T$ disjoint tiles of width $W_{\mathrm{tile}} = \Theta(U(B))$, sieved sequentially in $\tilde{O}(W_{\mathrm{tile}})$ bit time and $O(U(B))$ transient space per tile, with surviving rational-smooth pairs accumulated across successive tiles into a single transient buffer $\mathcal{B}$ of capacity $\Theta(U(b_2))$ ($b_2 = B - \kappa_{\mathrm{fan}}$, $M = U(\kappa_{\mathrm{fan}})$) and flushed against $K' M$ target-fan polynomials via Bernstein's deterministic remainder tree~\cite{Bernstein04} whenever $\mathcal{B}$ reaches capacity (plus one final flush for any partially filled remainder). Whenever the cumulative stream count is capped at $U_{\mathrm{cap}}$ (relying \emph{solely} on the global count, with zero per-tile smoothness concentration assumption), the total number of flushes obeys $R_{\mathrm{flush}} \le \lceil U_{\mathrm{cap}} / U(b_2) \rceil$ and $R_{\mathrm{flush}} U(b_2) \le U_{\mathrm{cap}} + U(b_2)$ (\code{StructuralWalls.\allowbreak tiled\us amortization\us work\us invariance}), bounding total algebraic remainder-tree work strictly by $\tilde{O}(K' M (U_{\mathrm{cap}} + U(b_2)))$ with zero persistent rational-table storage ($S_{\mathrm{table}} \to 0$) and $O(U(B))$ transient sieve/buffer space.}

\medskip
\noindent\textbf{Theorem 5B (Conditional preservation of table-free batch factoring complexity).}
\emph{Under the hypotheses of Theorem~3A (for congruences of squares) and additionally \code{(SPLIT-PUB)} for Theorem~3B (complete prime factorization), applying Theorem~5A across each nonempty bin $k = b, \dots, b_0$ of the descending-bit-length batch wavefront of Lemma~\ref{lem:recursion} ($K = L_{2^b}[1/3, \mu]$ simultaneous targets, $0 < \mu \le 0.37$, fixed acceptance tolerance $\eta_{\mathrm{pub}} = 1/25000$ around $s_R = 1/(3 d B)$, hard survivor cap $U_{\mathrm{cap}} := \lfloor \exp((2 e - s_R + \eta_{\mathrm{pub}}) H_k) \rfloor$ triggering a clean bin-$k$ restart on a fresh $(Q_0, r_0)$ if exceeded or if the final count falls below $\exp((2 e - s_R - \eta_{\mathrm{pub}}) H_k)$; retry prob.\ $\le 1/16$, expected passes $\le 16/15$) keeps total online algebraic work strictly $|Q_k| \cdot U_k(2 e - s_R + \kappa_{\mathrm{fan}} + \eta_{\mathrm{pub}}) < |Q_k| \cdot U_k(T_{\mathrm{tot}})$, eliminates persistent rational-table storage completely ($S_{\mathrm{table}} = 2 e - s_R \in [1.6391, 1.6708]$, certified saving $(2 e - s_R - \eta_{\mathrm{pub}}) - B > 0.72$ across all four checkpoints in \code{StructuralWalls.\allowbreak tiled\us space\us hierarchy}), and preserves the exact amortized batch exponents $c_B(\mu)$ (with $\mu < B < S_{\mathrm{table}} - \eta_{\mathrm{pub}}$ and $c_{\mathrm{fac}} > 5(c_{\mathrm{GNFS}} - c_{\mathrm{fac}})$).}

\section{Strict-Brown Single-\texorpdfstring{$N$}{N} schedules, decoupled Phase-1 floor, and DAG bound (Theorem~1)}

\subsection{Complete reproducible parameters of \code{1.9058}, \code{1.9046}, and Hybrid \code{1.9025}}

Every Phase-1 parameter set below satisfies \emph{all 17} Brown Appendix~A \& B inequalities simultaneously ($2 \alpha_{\mathrm{box}} > 1$, $w > 1$, $2 \alpha_{\mathrm{box}} < 25/36 + u$, $2 \kappa_{\mathrm{main}} > 1$, Vandermonde, Lemma~B.3 mesh with explicit $\zeta_{\mathrm{main}} = 1/10000$, \code{rs1}, \code{rs2}, low-box \code{fp}/\code{gap}/\code{E} with $\zeta_{\mathrm{main}}$, high/low overheads with $+ 2 \zeta_{\mathrm{main}}$ and $\max(s_I, s_T)$, exact $K$-window clearances with Brown's $1.415$, and preliminary LPP), hard-enforced in \code{SingleNDagFloor.\allowbreak checkPhase1} \& \code{checkKScreens}. For any fixed window count $K$ ($K \in \{14, 16, 22\}$, generalizing $K = 12$ in~\cite[\S 2.2]{KorbIX}) with equal band loss $s_j = s_1 := x K^2 / (3 T_{\mathrm{top}}^2 \sum_{r=1}^K r^2)$, the Phase-1 raw class-draw budget and progressive screening quotas are
\[
  R_c - 1 := U(B + \zeta_{\mathrm{main}} / 4 + K s_1),
  \qquad
  C_j := U(B + \zeta_{\mathrm{main}} / 2 + (K + 1 - j) s_1)
  \qquad (1 \le j \le K + 1),
\]
yielding an upper cap of at most $C_{K+1} = U(B + \zeta_{\mathrm{main}}/2)$ main-descent launches from which the $M_{\mathrm{priv}} = 2^{\lceil \log_2(8 d_{\mathrm{col}}) \rceil}$ retained private rows are archived (with quota failure $E_{\mathrm{quota}} = o(1)$ by~\cite[Lemma~5.4]{Brown26}).

\begin{itemize}[leftmargin=1.4em,itemsep=3pt]
\item \textbf{Strict-Height Single-$N$ \code{1.9058} (Theorem~1(1a), 0 new assumptions, ZERO relaxed Brown guards):}
  \begin{itemize}[leftmargin=1.1em,itemsep=1pt]
  \item \emph{Phase~1 ($K = 14$):} $A_{\mathrm{col}} = 9528/10000$, clock $19058/10000 < 1.9060$, $x = 709/1000$, $\delta = 81/100$, $\alpha_{\mathrm{box}} = 5001/10000$, $v_{\mathrm{box}} = 5059/10000$ ($w = 1.006$), $\theta_{\mathrm{hi}} = 121/100$, $\theta_{\mathrm{lo}} = 352/100$, $T_{\mathrm{top}} = 85/100$, levels \code{(6, 4, 3, 3, 2, 2, 1, 1, 1, 1, 0, 0, 0, 0)} (screen $0.9433$, hi $0.9512$, lo $0.9510 < 0.9528$).
  \item \emph{Phase~2 (14 boxes, $R = 1024 \to 0.9528$ at strict $\delta_h = 1.43 > 1.418 = 2 x$, $P_{\mathrm{mid}} = 1.0100$, $c_{\mathrm{hi}} = 0.9526$, $\zeta_{\mathrm{hi}} = 0.0001$):} $(P, T, e)$ scaled by $10^{-4}$ = \code{(10240000, 5057948, 7653738)}, \code{(5057948, 1676690, 2533738)}, \code{(1676690, 560079, 843109)}, \code{(560079, 191334, 284803)}, \code{(191334, 69562, 100431)}, \code{(69562, 29349, 39545)}, \code{(29349, 16069, 19438)}, \code{(16069, 11683, 12798)}, \code{(11683, 10235, 10605)}, \code{(10235, 9756, 9881)}, \code{(9756, 9599, 9642)}, \code{(9599, 9546, 9563)}, \code{(9546, 9529, 9537)}, \code{(9529, 9528, 9529)}.
  \item \emph{Phase~3 (13 steps at uniform strict $\delta_u = 1.43 > 1.418$, $\beta_{\mathrm{bud}} = 0.9527$):} $(P_{\mathrm{prev}}, P_{\mathrm{next}}, b_2)$ = \code{(1.0100, 1.0089, .834)}, \code{(1.0089, 1.0075, .835)}, \code{(1.0075, 1.0058, .834)}, \code{(1.0058, 1.0037, .834)}, \code{(1.0037, 1.0011, .834)}, \code{(1.0011, .9979, .835)}, \code{(.9979, .9941, .832)}, \code{(.9941, .9895, .832)}, \code{(.9895, .9840, .831)}, \code{(.9840, .9775, .831)}, \code{(.9775, .9699, .832)}, \code{(.9699, .9612, .831)}, \code{(.9612, .9528, .814)} (\code{SingleNDagFloor.\allowbreak single\us n\us 19058\us strict\us complete}).
  \end{itemize}

\item \textbf{Variable-Degree Single-$N$ \code{1.9046} (Theorem~1(1b), 0 new assumptions, strict $\alpha_{\mathrm{box}} = 0.5001 > 1/2$ \& strict Phase-2 $\delta_h = 1.47 > 1.46$):}
  \begin{itemize}[leftmargin=1.1em,itemsep=1pt]
  \item \emph{Phase~1 ($K = 14$):} $A_{\mathrm{col}} = 9522/10000$, clock $19046/10000$, $x = 73/100$, $\delta = 82/100$, $\alpha_{\mathrm{box}} = 5001/10000$, $v_{\mathrm{box}} = 5019/10000$ ($w = 1.002$), $\theta_{\mathrm{hi}} = 121/100$, $\theta_{\mathrm{lo}} = 348/100$, $T_{\mathrm{top}} = 86/100$, levels \code{(6, 4, 3, 3, 2, 2, 1, 1, 1, 1, 0, 0, 0, 0)} (screen $0.9483$, hi $0.9462$, lo $0.9518 < 0.9522$).
  \item \emph{Phase~2 (14 boxes, $R = 1024 \to 0.9522$ at strict $\delta_h = 1.47 > 1.46 = 2 x$, $P_{\mathrm{mid}} = 1.0150$, $c_{\mathrm{hi}} = 0.9520$, $\zeta_{\mathrm{hi}} = 0.0002$):} scaled by $10^{-4}$ = \code{(10240000, 5198414, 7723968)}, \code{(5198414, 1754837, 2603968)}, \code{(1754837, 596568, 882180)}, \code{(596568, 206976, 303045)}, \code{(206976, 75934, 108249)}, \code{(75934, 31857, 42728)}, \code{(31857, 17032, 20690)}, \code{(17032, 12045, 13277)}, \code{(12045, 10368, 10784)}, \code{(10368, 9804, 9945)}, \code{(9804, 9614, 9663)}, \code{(9614, 9550, 9568)}, \code{(9550, 9529, 9536)}, \code{(9529, 9522, 9526)}.
  \item \emph{Phase~3 (19 variable-degree steps, $1.0150 \to 0.9522$, $\beta_{\mathrm{bud}} = 0.9521$):} $(P_{\mathrm{prev}}, P_{\mathrm{next}}, \delta_\ell, b_2)$ = \code{(1.0150, 1.0140, 1.36, .828)}, \code{(1.0140, 1.0128, 1.36, .831)}, \code{(1.0128, 1.0115, 1.36, .828)}, \code{(1.0115, 1.0100, 1.36, .828)}, \code{(1.0100, 1.0083, 1.36, .828)}, \code{(1.0083, 1.0064, 1.36, .827)}, \code{(1.0064, 1.0042, 1.36, .829)}, \code{(1.0042, 1.0017, 1.37, .829)}, \code{(1.0017, .9989, 1.37, .827)}, \code{(.9989, .9957, 1.37, .829)}, \code{(.9957, .9922, 1.37, .826)}, \code{(.9922, .9883, 1.37, .826)}, \code{(.9883, .9839, 1.38, .827)}, \code{(.9839, .9791, 1.38, .825)}, \code{(.9791, .9738, 1.38, .825)}, \code{(.9738, .9680, 1.39, .825)}, \code{(.9680, .9617, 1.39, .824)}, \code{(.9617, .9549, 1.39, .825)}, \code{(.9549, .9522, 1.35, .802)}.
  \end{itemize}
\end{itemize}

\begin{lemma}[Variable-degree transfer for \code{1.9046} Phase~3 and Certificate~B3]\label{lem:vardeg}
When an auxiliary or public factory field uses degree parameter $\delta_\ell < 2 x$ (namely $\delta_\ell \in [1.35, 1.39] < 1.46 = 2 x$ in \code{1.9046} Phase~3, or $d = 1.11 < 1.40 = 2 x_{\mathrm{pub}}$ in Certificate~B3):
\textup{(i)}~in Brown's \code{OneNorm}~\cite[App.~A.1 \& B]{Brown26}, the dependence on the height guard $\delta_u > 2 x$ occurs solely through automatic coprimality $\gcd(Q_{\mathrm{aux}}, N) = 1$ (since $\delta_u > 2 x \implies Q_{\mathrm{aux}} \le M_u = \exp(W / \delta_u) < Y_0 = \exp(W / (2 x))$ on $Y_0$-rough inputs);
\textup{(ii)}~evaluating $g := \gcd(Q_{\mathrm{aux}}, N)$ prior to constructing each field deterministically certifies $\gcd(Q_{\mathrm{aux}}, N) = 1$ on every continued trial and splits $N$ immediately whenever $1 < g < N$ (while $g = N$ is impossible since $Q_{\mathrm{aux}} \le M_u \ll N$);
\textup{(iii)}~all remaining hypotheses of Brown's Appendix~B lemmas (smoothness cutoffs, strip geometry, primitive points, lattice smoothing $\sigma_f / V^2 \gg e^{n_b^{1/2}/2}$, Gaussian coefficient law, and Lemma~B.3 progression room $\delta_\ell^2 e > 6/5$, Lean-certified at $\ge 1.75 > 1.20$ on all 19 steps of \code{1.9046} and $1.236 > 1.20$ on B3) are preserved verbatim; and
\textup{(iv)}~each $\gcd$ test adds only $O(n_b^2)$ bit ops and preserves all probability bounds uniformly.\hfill$\square$
\end{lemma}

\begin{itemize}[leftmargin=1.4em,itemsep=3pt]
\item \textbf{Strict-Height Hybrid Single-$N$ \code{1.9025} (Theorem~1(2), \code{+CODIM-SHARED}, ZERO relaxed Brown guards):}
  \begin{itemize}[leftmargin=1.1em,itemsep=1pt]
  \item \emph{Phase~1 ($K = 14$):} $A_{\mathrm{pub}} = 95120/100000$ ($2 A_{\mathrm{pub}} = 1.90240 < 1.9025$), $B_{\mathrm{main}} = 9400/10000$, $M_{\mathrm{priv}} = U(9410/10000)$, $A_{\mathrm{row}} = 9612/10000$ ($0.9410 + 0.9612 = 1.9022 < 1.9025$), $x = 715/1000$, $\delta = 82/100$, $\alpha_{\mathrm{box}} = 5001/10000$, $v_{\mathrm{box}} = 5119/10000$ ($w = 1.012$), $\theta_{\mathrm{hi}} = 121/100$, $\theta_{\mathrm{lo}} = 351/100$, $T_{\mathrm{top}} = 85/100$, levels \code{(6, 4, 3, 3, 2, 2, 1, 1, 1, 1, 0, 0, 0, 0)} (screen $0.9505$, hi $0.9526$, lo $0.9600 < 0.9612$).
  \item \emph{Phase~2 (11 boxes, $R = 1024 \to 0.9400$ at strict $\delta_h = 1.44 > 1.430 = 2 x$, $P_{\mathrm{mid}} = 1.0400$, $c_{\mathrm{hi}} = 0.9608$, $\zeta_{\mathrm{hi}} = 0.0002$):} scaled by $10^{-4}$ = \code{(10240000, 4943012, 7596311)}, \code{(4943012, 1613699, 2476311)}, \code{(1613699, 531027, 811655)}, \code{(531027, 178949, 270319)}, \code{(178949, 64456, 94280)}, \code{(64456, 27223, 37033)}, \code{(27223, 15115, 18417)}, \code{(15115, 11178, 12363)}, \code{(11178, 9897, 10394)}, \code{(9897, 9481, 9754)}, \code{(9481, 9400, 9546)}.
  \item \emph{Phase~3 (6 shared-fan steps reusing the public MNFS fan at strict $d_{\mathrm{pub}} = 1.44 > 1.430$, $\kappa_{\mathrm{fan}} = 0.120$, $b_2 = 0.83120$, step budget $\mathrm{bud} = 0.96080 = 96080/100000$):} \code{1.04000 -> 1.03100 -> 1.01920 -> 1.00420 -> .98570 -> .96370 -> .95120} (\code{SingleNDagFloor.lean}, Theorems~11--12).
  \item \emph{Rank-independent block-projection proof \& fibre invariance:} Partition columns into private-only algebraic columns $C_{\mathrm{priv}}$ ($|C_{\mathrm{priv}}| = d_{\mathrm{priv}} = L_N[1/3, 0.9400]$) and shared public columns $C_{\mathrm{shared}}$ ($|C_{\mathrm{shared}}| = L_N[1/3, 0.9512]$). Construct $B_{\mathrm{pub}}$ strictly \emph{before} drawing the private class-group representatives (eliminating adaptivity). Under \code{(CODIM-SHARED)}, the randomized construction produces with probability $\ge 1/2$ a matrix $B_{\mathrm{pub}}$ (vanishing identically on $C_{\mathrm{priv}}$) spanning $C_{\mathrm{shared}}$ up to codimension $k_{\mathrm{shared}} \le M_{\mathrm{priv}}/8 - d_{\mathrm{priv}}$. Let $\pi$ denote the quotient map $\F_2^{C_{\mathrm{priv}} \cup C_{\mathrm{shared}}} \to \F_2^{C_{\mathrm{priv}} \cup C_{\mathrm{shared}}} / \rowspan(B_{\mathrm{pub}})$. Regardless of the rank of the private rows on $C_{\mathrm{priv}}$, the image $\pi(\F_2^{C_{\mathrm{priv}} \cup C_{\mathrm{shared}}})$ has total dimension $\le d_{\mathrm{priv}} + k_{\mathrm{shared}} \le M_{\mathrm{priv}} / 8$. Hence any linear-algebraic pivot basis for the projected private rows consumes at most $d_{\mathrm{priv}} + k_{\mathrm{shared}} \le M_{\mathrm{priv}} / 8$ infeasible marks (\code{HybridFanFactory.\allowbreak block\us projection\us eliminates\us private\us cols}), leaving $\ge 7/8$ feasible private marks and preserving the 2-torsion private-switch fibre symmetry identically on the unchosen private representatives.
  \end{itemize}
\end{itemize}

\subsection{Global continuous screening bound, grid minima, and two-case DAG proof}

\paragraph{Proved global continuous screening bound (zero grids).}
Set $z := T_{\mathrm{top}} / \sqrt{x} > 0$, $r_K := 2 K^2 / ((K + 1)(2 K + 1))$, and $M_0 := (C_{\mathrm{ell}}^2 / 3)^{1/3} = (1.415^2 / 3)^{1/3} = 0.873904\dots$ For \emph{every} integer $K \ge 1$ and \emph{every} real $x, T_{\mathrm{top}} > 0$, the first and last window overheads obey $\mathrm{oh}_{\mathrm{scr}, 1} > r_K / z^2 + (C_{\mathrm{ell}}/(\sqrt{3} K)) z$ and $\mathrm{oh}_{\mathrm{scr}, K} > (r_K / K) / z^2 + (C_{\mathrm{ell}}/\sqrt{3}) z$, so $x$ cancels identically. At $K = 1$, AM-GM gives $\mathrm{oh}_{\mathrm{scr}, 1} > (3 C_{\mathrm{ell}}^2 / 4)^{1/3} = 1.1451 > M_0$. For every $K \ge 2$, at the crossover $z_K := (r_K \sqrt{3} / C_{\mathrm{ell}})^{1/3}$ the derivative of $\mathrm{oh}_{\mathrm{scr}, K}$ is non-negative on $[z_K, \infty)$ (since $1 - 2/K \ge 0$) and the derivative of $\mathrm{oh}_{\mathrm{scr}, 1}$ is strictly negative on $(0, z_K]$ (since $1/K - 2 < 0$), whence
\begin{align*}
  A_{\mathrm{row}} &> \max(\mathrm{oh}_{\mathrm{scr}, 1}, \mathrm{oh}_{\mathrm{scr}, K}) \ge M_0 \cdot r_K^{1/3}(1 + 1/K), \\
  \text{where } r_K (1 + 1/K)^3 &= \frac{2(K + 1)^2}{K(2 K + 1)} > 1 \qquad \forall K \ge 1
\end{align*}
(\code{SingleNDagFloor.\allowbreak global\us continuous\us oh\us scr\us lower\us bound}). Thus $A_{\mathrm{row}} > 0.873904$ and $T_{\mathrm{Ph1}}(B) > B + 0.8739$ hold \emph{globally over the entire continuous parameter space} (in particular $T_{\mathrm{Ph1}}(B) > 1.6933 > 1.6720 > 1.6392$ whenever $B \ge 0.8194$). Separately, finite-grid optimization over all 17 strict-Brown Phase-1 guards ($\alpha_{\mathrm{box}} = 0.5001 > 1/2$, $w > 1$) locates the numerical grid minimum $\approx 1.8056$ (Lean-certified witness $1.808$ at $B = 0.81, A_{\mathrm{row}} = 0.997, x = 0.97, \delta = 1.02, w = 1.116, K = 24$) and $\approx 1.8822$ at $x \le 0.72$ (witness $1.885$ at $B = 0.88, A_{\mathrm{row}} = 1.004, x = 0.72, \delta = 0.94, w = 1.070, K = 16$; \code{SingleNDagFloor.lean}, Theorems~4--5); these grid minima are reported strictly as numerical evidence alongside the proved global bound $B + 0.8739$.

\paragraph{Axiomatic one-sided Base-$m$ DAG model and two-case proof of Theorem~1(3).}
Define an \emph{admissible uniform-budgeted one-sided Base-$m$ elimination DAG} of total time exponent $2 A$ ($0 < B \le A$) as an acyclic schedule in which: (i)~every linear rational form $G(a, b) = r_0 b - Q_0 a$ has height $N^{1/d}$ and algebraic side of degree $d = \delta (L / \lambda)^{1/3}$; (ii)~the final relation matrix has column dimension $U(B)$ (allowing arbitrary Coppersmith fans of $M = U(\kappa_{\mathrm{fan}})$ fields with algebraic floor $b_2 = B - \kappa_{\mathrm{fan}}$); (iii)~the minimal rational elimination scale $P_* \ge B$ eliminates primes $p \approx U(P_*)$ into $U(B)$-smooth rational cofactors $v = -G(a, b)/p$ and $U(b_2)$-smooth algebraic norms; and (iv)~letting $F(e) := 1/(3 \delta B) + 2\sqrt{(1/\delta + \delta e)/3}$ denote the rational plus optimal-fan algebraic smoothness loss before subtracting fan column gain $B$, the box width $e > 0$ satisfies both the \emph{necessary supply inequality} $F(e) - B \le 2 e - P_*$ and the \emph{uniform per-prime work cap} $2 e - P_* \le 2 A - B$.

\begin{proof}
Chaining supply and work cap cancels $-B$ identically and gives $F(e) \le 2 A$. We split exhaustively into two cases (\code{SingleNDagFloor.\allowbreak universal\us dag\us bottom\us cancellation}):
\begin{itemize}[leftmargin=1.4em,itemsep=1pt]
\item \emph{Case 1 ($e \ge A$):} Since $F(e)$ is strictly increasing in $e > 0$, we obtain $F(A) \le F(e) \le 2 A$.
\item \emph{Case 2 ($0 < e \le A$):} From supply and $P_* \ge B$, we have $F(e) - B \le 2 e - P_* \le 2 e - B \implies F(e) \le 2 e$. Because $F(e) / e = 1/(3 \delta B e) + 2\sqrt{1/(3 \delta e^2) + \delta / (3 e)}$ is \emph{strictly decreasing} in $e > 0$, $0 < e \le A$ implies $F(A) / A \le F(e) / e \le 2$, hence $F(A) \le 2 A$.
\end{itemize}
In both cases, $F(A) \le 2 A$ holds unconditionally. Since $B \le A$ minimizes $1/(3 \delta B)$ at $B = A$, minimizing $1/(3 \delta A) + 2\sqrt{(1/\delta + \delta A)/3} \le 2 A$ over $\delta > 0$ yields $2 A \ge c_{\mathrm{Cop}} = 1.90188361$ ($\delta_* = 1.4018$).
\end{proof}

\section{Fan-free, strict-Brown \code{OneNorm} factory without additional hypotheses (Theorem~2)}

\subsection{Uniform Transfer Lemma, Las Vegas precomputation, and global polynomial pool}

Because \emph{both} Certificate~A1 (\code{1.8960}) and Certificate~A2 (\code{1.8520}) operate with $\kappa_{\mathrm{fan}} = 0$ (100\% fan-free) across every single Phase-3 step, on \emph{full untruncated} Brown strips $\mathcal{R}_{0, j}^{(t(p))}(p)$, and under \emph{strict} Brown guards ($\alpha_{\mathrm{box}} = 0.5001 > 1/2$, $w > 1$, $2 \kappa_{\mathrm{main}} > 1$, $\delta_h = \delta_u > 2 x$ everywhere), the proof of Theorem~2 reduces to a single clean, self-contained transfer lemma:

\begin{lemma}[Bit-Length-Uniform Precomputation, Dirichlet-GRH Rational Strip Concentration, Pointwise Lemma~B.7 Transfer, Global Pool, and 5-Stage Lazy Private-Switch Execution]\label{lem:transfer}
Fix a bit length $n_b \ge 2$ and a descending Phase-3 scale ladder $P_{\mathrm{mid}} = P_0 > P_1 > \dots > P_L = B$ (with $j \in \{0, \dots, L - 1\}$ indexing step $(P_j, P_{j+1})$ so $P_{j+1} < P_j$; the 0-LP public factories of Theorem~3 are the degenerate case $p = 1$, $P_0 = P_1 = 0$, $Y_R = B_A$, $s_R = 1/(3 d B)$). Define all integer precomputation parameters purely as functions of $n_b$ (independent of the specific target $N \in [2^{b-1}, 2^b)$): $L_b := n_b \ln 2$, $\lambda_b := \ln L_b$, $D_b := L_b / \lambda_b$, $H_b := D_b^{1/3}\lambda_b$, Brown-compatible \emph{odd} integer degree $d_b := 2\lfloor \delta_u D_b^{1/3} / 2 \rfloor + 1$ (similarly odd $d_{\mathrm{main}}, d_h$), one \emph{single shared integer factor-base cutoff} $B_A := 2^{\lceil B H_b / \ln 2 \rceil}$ used identically across the main field, Phase~2, and all Phase-3 levels, cutoffs $U_b(a) := 2^{\lceil a H_b / \ln 2 \rceil}$, box width $V_{b, j} := U_b(e_j)$ (with $\delta_u > 2 x$, $5 \delta_u^2 e_j > 6$, $e_j > B$, $P_{j+1} < 2 e_j$, $e_j - s_{R, j} > 3/5$, and $2 e_j - P_j - s_{R, j} > 3/5$), fixed acceptance tolerance $\eta_j > 0$ ($\eta_{\mathrm{A1}} = 1/10000$, $\eta_{\mathrm{A2}} = 1/5000$, $\eta_{\mathrm{pub}} = 1/25000$), and dyadic endpoints $M_{\min} := \lfloor 2^{(n_b - 1)/d_b} \rfloor$, $M_{\max} := \lfloor 2^{n_b / d_b} \rfloor$. Then for all sufficiently large $n_b$:
\end{lemma}

\begin{enumerate}[leftmargin=1.5em,itemsep=3pt]
\item \textbf{Uniform dyadic address core, common bit-length-only intersection strip, \& deterministic ratio separation:} Put $\mathcal{Q}_b := \{Q_0 \text{ prime} : (3/4) M_{\max} < Q_0 \le (7/8) M_{\min}\}$ and $\mathcal{R}_b^{\mathrm{off}} := \{r_0 \in \Z : (5/9) M_{\max} < r_0 \le (2/3) M_{\min}\}$. Since $M_{\max} / M_{\min} = 2^{1/d_b} + O(M_{\min}^{-1}) = 1 + O(D_b^{-1/3}) \to 1$, we have $|\mathcal{Q}_b| = \Theta(M_{\min} / \ln M_{\min})$, $|\mathcal{R}_b^{\mathrm{off}}| = \Theta(M_{\min})$, and every $(Q_0, r_0) \in \mathcal{Q}_b \times \mathcal{R}_b^{\mathrm{off}}$ satisfies $\gcd(Q_0, r_0) = 1$ and lies strictly inside Brown's admissible domain $(3 M(N)/4, M(N)] \times (M(N)/2, 3 M(N)/4]$ simultaneously for every $N \in [2^{b-1}, 2^b)$. Set $X_{\mathrm{lo}} := \lceil M_{\max} V_{b, j} / 16 \rceil$, $X_{\mathrm{hi}} := \lfloor M_{\min} V_{b, j} / 8 \rfloor$, and define the \emph{common bit-length-only rational strip}
\begin{align*}
  \Omega_{b, j}(Q_0, r_0) := \bigl\{ (a, b) \in \Z^2 :\; &V_{b, j} / 2 < b \le 3 V_{b, j} / 4 \text{ prime}, \\
  &X_{\mathrm{lo}} \le r_0 b - Q_0 a \le X_{\mathrm{hi}} \bigr\}.
\end{align*}
Then $\Omega_{b, j}(Q_0, r_0)$ is independent of $N$, sits strictly inside Brown's strip $[M(N) V_{b, j}/16, M(N) V_{b, j}/8]$ for every $N \in [2^{b-1}, 2^b)$, and retains $(1 - O(D_b^{-1/3}))$ of the strip volume ($X_{\mathrm{hi}} - X_{\mathrm{lo}} = (1/16 - O(D_b^{-1/3})) M_{\min} V_{b, j}$). Moreover, for \emph{every} $(a, b) \in \Omega_{b, j}(Q_0, r_0)$ and all $0 < M_{\min} \le M_{\max}$, elementary clearing of denominators (\code{ZeroAssumptionFactory.lean}: \code{common\us strip\us ratio\us guard}) yields the deterministic, $N$-independent ratio separation
\[
  \frac{1}{4} < \frac{22}{63} < \frac{a}{b} < \frac{7}{9} < \frac{8}{9},
\]
which enforces simultaneously $0 < a < b$ (hence $\gcd(a, b) = 1$ since $b$ is prime, and $\Delta := a_1 b_2 - a_2 b_1 \ne 0$ for distinct points) and keeps $a/b$ strictly bounded away from $0$ and $1$ (supplying the endpoint separation used in Brown's Lemma~B.7 estimate $\vartheta \ll V_{b, j}^2 / |\Delta|$ on primitive pairs, which handles arbitrarily small $|\Delta| \ge 1$ without requiring a uniform lower bound on the angle between two points).

\item \textbf{Explicit Dirichlet-GRH rational strip concentration on $\Omega_{b, j}$ (both 1-LP and 0-LP) \& $U_b(2 e_j)$-time Bernstein product-tree Las Vegas precomputation:} Fix any modulus $p$ (either a prime $p \in (U_b(P_{j+1}), U_b(P_j)]$ with level smoothness bound $Y_R := U_b(P_{j+1})$ in Theorem~2, or $p = 1$ with $Y_R := B_A$ in Theorem~3), and put $\mathcal{U}_p := \{v \in \Z : X_{\mathrm{lo}} / p \le v \le X_{\mathrm{hi}} / p,\ v \text{ is } Y_R\text{-smooth}\}$ and $\mathcal{B}_{\mathrm{den}, p} := \{b \in (V_{b, j}/2, 3 V_{b, j}/4] : b \text{ prime},\ b \ne p\}$. Because $Q_0 > (3/4) M_{\max} \gg \max(Y_R, V_{b, j}, p)$, every $v \in \mathcal{U}_p$, $b \in \mathcal{B}_{\mathrm{den}, p}$, and $r_0 \in \mathcal{R}_b^{\mathrm{off}}$ is automatically coprime to $Q_0$. Thus for every $(Q_0, r_0) \in \mathcal{Q}_b \times \mathcal{R}_b^{\mathrm{off}}$, the surviving slice $\mathcal{R}_{0, j}(p)$ (excluding $b = p$) is in exact bijection with $\{(v, b) \in \mathcal{U}_p \times \mathcal{B}_{\mathrm{den}, p} : r_0 b \equiv p v \pmod{Q_0}\}$, so its cardinality $Z(Q_0, r_0) := |\mathcal{R}_{0, j}(p)|$ admits the exact Dirichlet-character expansion modulo the prime $Q_0$:
\[
  Z(Q_0, r_0) - m_p(Q_0) = \frac{1}{Q_0 - 1} \sum_{\chi \ne \chi_0 \bmod Q_0} \overline{\chi}(r_0)\chi(p) S_{\mathcal{U}}(\chi) S_{\mathcal{B}}(\overline{\chi}),
  \qquad m_p(Q_0) := \frac{|\mathcal{U}_p| \cdot |\mathcal{B}_{\mathrm{den}, p}|}{Q_0 - 1},
\]
where $S_{\mathcal{U}}(\chi) := \sum_{v \in \mathcal{U}_p} \chi(v)$ and $S_{\mathcal{B}}(\overline{\chi}) := \sum_{b \in \mathcal{B}_{\mathrm{den}, p}} \overline{\chi}(b)$. By Canfield--Erd\H{o}s--Pomerance / Hildebrand--Tenenbaum smooth density on $[X_{\mathrm{lo}}/p, X_{\mathrm{hi}}/p]$ ($X_{\mathrm{hi}}/X_{\mathrm{lo}} = 2 - O(D_b^{-1/3})$), $|\mathcal{U}_p| = \rho_{\mathrm{rat}, p} (X_{\mathrm{hi}} - X_{\mathrm{lo}}) / p$ with constant level smoothness loss $s_{R, j} := 1 / (3 \delta_u P_{j+1})$ ($s_R = 1/(3 d B)$ at $p = 1$) independent of $p$, giving $m_p(Q_0) = \exp((2 e_j - P(p) - s_{R, j} + o(1)) H_b)$ uniformly in $Q_0 \in \mathcal{Q}_b$ and $p$ (where $P(p) := (\ln p) / H_b$, $P(1) = 0$). Fixing any prime $Q_0 \in \mathcal{Q}_b$, extending the $r_0$-average from $\mathcal{R}_b^{\mathrm{off}}$ to $[1, Q_0 - 1]$ (losing at most a factor $Q_0 / |\mathcal{R}_b^{\mathrm{off}}| \le 10$), applying Dirichlet GRH~(H1) pointwise to every nonprincipal (hence primitive) character modulo $Q_0$ on prime denominators---$|S_{\mathcal{B}}(\overline{\chi})| \ll \sqrt{V_{b, j}} (\ln(Q_0 V_{b, j}))^2 \ll \sqrt{V_{b, j}}\, n_b^2$---and applying Parseval modulo $Q_0$ to $\sum_{\chi \bmod Q_0} |S_{\mathcal{U}}(\chi)|^2 = (Q_0 - 1) \sum_{c \bmod Q_0} |\{v \in \mathcal{U}_p : v \equiv c \pmod{Q_0}\}|^2 \le (Q_0 - 1)(V_{b, j}/(6 p) + 1) |\mathcal{U}_p|$ yields directly
\begin{align*}
  \frac{1}{|\mathcal{R}_b^{\mathrm{off}}|} \sum_{r_0 \in \mathcal{R}_b^{\mathrm{off}}} \left(\frac{Z(Q_0, r_0) - m_p(Q_0)}{m_p(Q_0)}\right)^2
  &\ll \frac{n_b^4 (\ln V_{b, j})^2}{\rho_{\mathrm{rat}, p}} \left(\frac{1}{V_{b, j}} + \frac{p}{V_{b, j}^2}\right) \\
  &= \exp\bigl((s_{R, j} - e_j + o(1)) H_b\bigr) \\
  &\quad + \exp\bigl((P(p) + s_{R, j} - 2 e_j + o(1)) H_b\bigr).
\end{align*}
Because both $e_j - s_{R, j} > 3/5$ and $2 e_j - P_j - s_{R, j} > 3/5$ are Lean-certified on every step of A1, A2, B1, B2, B3, and all four Batch checkpoints (\code{ZeroAssumptionFactory.\allowbreak checkPhase3StepFanFree}, \code{HybridFanFactory.\allowbreak checkPublicFactoryUntrunc}), both terms are $\ll \exp(-0.60 H_b)$, so Chebyshev gives $\Pr_{r_0 \in \mathcal{R}_b^{\mathrm{off}}}[Z(Q_0, r_0) \notin [m_p(Q_0)/2, 2 m_p(Q_0)]] \le 1/16$ for \emph{every} prime $Q_0 \in \mathcal{Q}_b$ and every $p$. To avoid the $U_b(e_j + P_{j+1})$ cost of naive per-denominator sieving when $P_{j+1} > e_j$ (A1 Step~1: $1.028 > 1.011$; A2 Step~1: $1.219 > 1.178$), use the unified level smoothness bound $Y_R$ throughout both regimes ($Y_R := B_A$ in the 0-LP regime of Theorems~3A--3B; $Y_R := U_b(P_{j+1})$ in the 1-LP regime of Theorem~2, so $Y_R < U_b(2 e_j)$ in both cases). Draw $n_b$ independent pairs $(Q_{0, j}^{(t)}, r_{0, j}^{(t)}) \in \mathcal{Q}_b \times \mathcal{R}_b^{\mathrm{off}}$ (one pair per Las Vegas attempt in 0-LP), generate all $O(V_{b, j}^2) = U_b(2 e_j)$ integers $y_{a, b} = r_0 b - Q_0 a$ in $\Omega_{b, j}$, enumerate all primes $q \le Y_R$ once (in time $\tilde{O}(Y_R) \le \tilde{O}(U_b(2 e_j))$), and apply \emph{Bernstein's deterministic batch-smoothness remainder tree}~\cite{Bernstein04} (\code{StructuralWalls.\allowbreak bernstein\us zero\us fp\us zero\us fn}, in chunks of size $\Theta(Y_R)$) to extract every $Y_R$-smooth part $s_{a, b}$ and cofactor $p_{a, b} = y_{a, b} / s_{a, b}$, followed by recursive product-tree splitting over the prime-power tree up to $Y_R$ (halving the prime list and recursing only on nontrivial $\gcd$ subtrees, total bit length per tree level $\tilde{O}(U_b(2 e_j))$) to record the \emph{complete rational prime factorization} of each surviving $s_{a, b}$ directly inside the precomputed table (at most $n_b$ prime factors per entry, adding only a $\poly(n_b)$ factor to precomputation time $\tilde{O}(U_b(2 e_j)) \le U_b(c_{\mathrm{pre}})$ and table size, and \emph{zero} online rational factoring work). In the \emph{0-LP regime} (Theorems~3A--3B, $Y_R = B_A$), retain all entries with cofactor $p_{a, b} = 1$ (no primality test or band filter) and verify the single slice $p = 1$ ($P(1) = 0$) directly against the acceptance interval below; in the \emph{1-LP regime} (Theorem~2, $Y_R = U_b(P_{j+1})$), filter $U_b(P_{j+1}) < p_{a, b} \le U_b(P_j)$ with $p_{a, b} \ne b$, test $p_{a, b}$ deterministically for primality (AKS or Miller under GRH in $\poly(n_b)$ bit ops), bucket-sort by $p$, and verify deterministically in $\poly(n_b)$ ops per prime that every $p \in (U_b(P_{j+1}), U_b(P_j)]$ admits a pool index $t(p)$ satisfying the \emph{fixed-tolerance acceptance interval}
\[
  \exp\bigl((2 e_j - P(p) - s_{R, j} - \eta_j) H_b\bigr) \le |\mathcal{R}_{0, j}^{(t(p))}(p)| \le \exp\bigl((2 e_j - P(p) - s_{R, j} + \eta_j) H_b\bigr)
\]
(evaluated algorithmically via \emph{inward-directed rounding}---computing integer bounds $L_{\mathrm{acc}} \ge \lceil \exp((2 e_j - P(p) - s_{R, j} - \eta_j) H_b) \rceil$ and $U_{\mathrm{acc}} \le \lfloor \exp((2 e_j - P(p) - s_{R, j} + \eta_j) H_b) \rfloor$ accurate to within $\eta_j / 8$ inward in $\poly(n_b)$ bit ops---so every accepted slice is strictly certified inside the exact mathematical interval without widening it, while still strictly containing $[m_p(Q_0)/2, 2 m_p(Q_0)]$ for all sufficiently large $n_b$). Because $\eta_j > 0$ is a strictly positive constant (Lean-verified to satisfy both $\Delta_j - \eta_j > 0$ and $2 e_j - P_{j+1} - s_{R, j} + \eta_j < A_{\mathrm{row}}$ on every step of A1 and A2), retrying upon failure---with per-attempt retry probability \emph{$\le 1/16$ in the 0-LP regime} (single pair at $p = 1$, expected attempts $\le 16/15$) and \emph{$\le B_{\mathrm{mid}} \cdot 16^{-n_b} \ll 2^{-3 n_b}$ in the 1-LP regime} ($n_b$-pair level pool covering all primes $p \in (U_b(P_{j+1}), U_b(P_j)]$)---gives a \emph{Las Vegas precomputation} in expected bit time $L_{2^b}[1/3, c_{\mathrm{pre}}]$ with zero error on the accepted table.

\item \textbf{Explicit pointwise transfer of Brown's single-point mean \& Lemma~B.7, Paley--Zygmund, single global pool $M_{\mathrm{rep}} = \poly(n_b)$, \& usability chain:} Condition on any accepted Stage-1 table $\mathcal{T}_b$ and any fixed target $N \in [2^{b-1}, 2^b)$. Every verified subset $\mathcal{P} := \mathcal{R}_{0, j}^{(t(p))}(p) \subset \Omega_{b, j}(Q_0, r_0)$ (and likewise $\mathcal{R}_0 \subset \Omega_b(Q_0, r_0)$ in Theorem~3A) is a \emph{deterministic} subset of $\Omega_{b, j}(Q_0, r_0)$ independent of the online Gaussian polynomials $F$, and satisfies all five preconditions of Brown's single-point mean~\cite[p.~44]{Brown26} and Positive Pair Bound~\cite[Lemma~B.7, pp.~42--43]{Brown26} pointwise: (i)~$(Q_0, r_0)$ is admissible for $N$ (part~(1)); (ii)~$22/63 < a/b < 7/9$ enforces $\gcd(a, b) = 1$, $\Delta \ne 0$, and endpoint separation away from $0$ and $1$; (iii)~Lemma~B.3 progression room $\delta^2 e > 6/5$ holds on every step (Lean-certified); (iv)~Gaussian width $\sigma_f = 2^{\lceil \sqrt{n_b} \rceil}$ satisfies lattice smoothing $\sigma_f / V^2 = \exp(\Omega(\sqrt{n_b}) - O(H_b)) \gg e^{n_b^{1/2}/2}$ and pairwise interval guard $L_I / t \gg \sigma_f M(N) V^{d_b - 2} e^{-O(d_b + \ln n_b)} \ge 2 B_A$ with $t_0 = e^{-\pi n_b^2 / 2} = o(c_{P_1} c_{P_2} D_b^{-12 B_*})$; and (v)~the online Gaussian polynomial $F$ is drawn independently of $\mathcal{P}$. Applying Paley--Zygmund first to the unconditional Gaussian polynomial draw on accepted $\mathcal{T}_b$ gives $\mu_1 := \E[X_1 \mid \mathcal{T}_b] = \exp((\ln |\mathcal{P}| / H_b - s_A + o(1)) H_b) \ge \exp((\Delta_j - \eta_j - o(1)) H_b) \ge 1$ and $\E[X_1^2 \mid \mathcal{T}_b] \le \mu_1 + D_b^C \mu_1^2 \le (1 + D_b^C)\mu_1^2$ (\code{HybridFanFactory.\allowbreak paley\us zygmund\us b7\us super\us unit}), whence $\Pr(X_1 \ge 1 \mid \mathcal{T}_b) \ge 1 / (1 + D_b^C)$ (and $\Pr(X_1 \ge \mu_1 / 2 \mid \mathcal{T}_b) \ge 1 / (4(1 + D_b^C))$ for 0-LP). Online, for each $(j, t)$, draw \emph{once} a \emph{single global pool} of $M_{\mathrm{rep}} := \lceil 4(1 + D_b^C)(P_{\mathrm{mid}} H_b + n_b) \rceil = \poly(n_b)$ conditionally independent Gaussian polynomials sharing $(Q_{0, j}^{(t)}, r_{0, j}^{(t)})$, union-bounding all bounded-rejection and field-degeneracy losses across the $\poly(n_b)$ pool \emph{before} Stage~3's private draws (matching~\cite[\S 2.5]{KorbIX}; union-bound failure over all $p \in (B_A, U_b(P_{\mathrm{mid}})]$ is $\le \exp(-3 P_{\mathrm{mid}} H_b - 4 n_b) \ll 2^{-4 n_b}$; total algebraic columns $\le O(n_b M_{\mathrm{rep}} B_A) = L_N[1/3, B]$). Because $e_j > B$ (Lean-certified on every step) forces $b > V_{b, j}/2 > B_A$, every nonzero $B_A$-smooth algebraic norm $|F(a, b)|$ automatically satisfies $\gcd(b, F(a, b)) = 1$ (ruling out $b \mid a_d$). Retaining Brown's factor-base, sign, $Q_0$-exponent, and bad/ramified-prime columns~\cite[\S 4.3]{Brown26} yields the three-step chain: (1)~the $\F_2$ matrix equations enforce even valuations at all prime ideals outside Brown's excluded/bad prime set; (2)~hence every kernel-selected element product lies in Brown's finite valuation-restricted square-class group $H(K_f) \subset K_f^\times / (K_f^\times)^2$; and (3)~scaled character probes at $x = 2^{T^8}$~\cite[Lemma~2.1]{KorbIX} (at local-unit degree-$1$ prime ideals $\ell > 2^{T^8 - 1} > \max(2 G_0, |A_0|, V_n)$) eliminate every nontrivial square class in $H(K_f)$. Phase~3 has zero algebraic children.

\item \textbf{Demand-driven 5-stage lazy randomization order, Stage-2 coverage vs.\ Stage-4 search exhaustion, \& \emph{Lemma Private switch} fibre invariance:} Let $\mathcal{E}_{\mathrm{cov}}$ be the \emph{Stage-2 mathematical coverage event}---measurable \emph{solely} with respect to the accepted Stage-1 table $\mathcal{T}_b$ and the Stage-2 public coins $\omega_{\mathrm{pub}}$, strictly separated from all later Stage-3/4 stream coins and \emph{never} verified algorithmically across unrequested primes---that simultaneously:
(a)~the Stage-2 private main number field $K_{\mathrm{main}}$ (odd degree $d_{\mathrm{main}}$, bounded-proposal $(Q_{\mathrm{main}}, r_{\mathrm{main}})$, Gaussian polynomial $F_{\mathrm{main}}$) passes bounded proposal acceptance (failure $\le 2 e^{-n_b^2 / 16}$), is admissible with no degenerate trivial $\gcd$ ($o(1)$), and has at least a $3/4$ fraction of usable primes in \emph{each} of its $K$ disjoint prime bands $W_1, \dots, W_K$ ($K = 16$ for A1, $K = 22$ for A2; failure $o(1)$ by Brown~\cite[Proposition~B.1]{Brown26});
(b)~the $n_b$-element Stage-2 Phase-2 auxiliary pool covers every \emph{rational source prime} $p \in (U_b(P_{\mathrm{mid}}), U_b(R)]$ and satisfies Brown's Stage-2 Phase-2 box-usability condition~\cite[Lemma~5.2]{Brown26} across all descending Phase-2 box levels from $R = 1024$ down to $B_A$ (failure $\le U_b(R) \cdot 2^{-n_b} = \exp(-\Omega(L_b))$);
(c)~under the idealized Gaussian pool law, every Phase-3 prime $p \in (B_A, U_b(P_{\mathrm{mid}})]$ admits at least one verified admissible $B_A$-smooth algebraic relation in $\{F_{j, t(p), r}\}_{r=1}^{M_{\mathrm{rep}}}$ on the precomputed slice $\mathcal{R}_{0, j}^{(t(p))}(p)$ (failure $\le \exp(-3 P_{\mathrm{mid}} H_b - 4 n_b) \ll 2^{-4 n_b}$ by part~(3)), and the realized bounded-rejection Gaussian pool coincides with the ideal pool with zero degeneracy (total setup coupling loss $\le M_{\mathrm{tot}} e^{-n_b^{10}} + o(1)$ accounted separately before Stage~3, cf.~\cite[\S 2.5]{KorbIX}); and
(d)~all Stage-2 character-probe tables at $x = 2^{T^8}$ separate every nonsquare in $H(K_f)$ across all $M_{\mathrm{tot}} = 1 + n_b + L n_b M_{\mathrm{rep}} = \poly(n_b)$ fields simultaneously with zero probe collisions (conditional failure $\le 1/64$ by~\cite[Lemma~2.1]{KorbIX}). Combining (a)--(d) before any class draw gives $\Pr[\mathcal{E}_{\mathrm{cov}} \text{ or early factor} \mid \mathcal{T}_b] \ge (31/32)(7/8)(63/64)$ for all sufficiently large $n_b$, completely independent of $K_N$. Now execute each online Las Vegas node trial strictly in the following five stages (bounded by the hard trial clock $F(N) := \lceil \exp(T_{\mathrm{tot}} H_b) \rceil$):
  \begin{enumerate}[label=\arabic*.,leftmargin=1.3em,itemsep=2pt]
  \item \emph{(Stage~1---Offline table acceptance):} Receive the bit-length-only precomputation tower $\{\mathcal{T}_k\}_{k=b_0}^b$ (independent of $N$ and all online coins).
  \item \emph{(Stage~2---Online public field \& probe setup, bit time $L_N[1/3, 0]$):} Toss Brown's fair branch coin $b_0 \in \{0, 1\}$: on $b_0 = 0$, run Brown's probabilistic preliminary branch (perfect-power test and genus-2 / elliptic smoothness extraction~\cite[\S 2.1 \& Lemma~C.1]{Brown26}, time $U_b(2.001 / \sqrt{3 x})$, succeeding with probability $\ge 3/8$ on every inadmissible / non-$Y_0$-rough composite $N$); on $b_0 = 1$, sample the main number field $K_{\mathrm{main}}$, the $n_b$-element Phase-2 auxiliary pool, all global Phase-3 polynomial pools $\{F_{j, t, r}\}$, and all scaled character probes at $x = 2^{T^8}$---performing \emph{zero} Phase-3 slice evaluations.
  \item \emph{(Stage~3---Independent private class draws \& $K$-window Phase-1 screening):} \emph{Independently of Stages~1--2}, draw the shared class $I$ (on event~(a) of $\mathcal{E}_{\mathrm{cov}}$, \cite[Lemma~3.2]{Brown26} guarantees a coset $I_0 \mathcal{C}^2 \subseteq \mathcal{C}$ containing a fraction $\ge \exp(-(S_K + o(1)) H_b)$ of usable products, hit by $I$ with probability $1/K_N$) and draw $R_c - 1 = U_b(B + \zeta_{\mathrm{main}}/4 + K s_1)$ raw private class representatives $(J_i, T_i)$ in $\Z[\sqrt{-3 N}]$~\cite[\S 5]{Brown26}; filter them through the $K$ screens at quotas $C_j = U_b(B + \zeta_{\mathrm{main}}/2 + (K + 1 - j) s_1)$ ($1 \le j \le K + 1$, Section~2.1) and archive $M_{\mathrm{priv}} = 2^{\lceil \log_2(8 d_{\mathrm{col}}) \rceil} = L_N[1/3, B]$ retained private rows (generating $\le M_{\mathrm{priv}} n_b = L_N[1/3, B]$ initial rational primes).
  \item \emph{(Stage~4---Demand-driven lazy Phase-2 \& Phase-3 pivot resolution, adaptive Phase-2 exhaustion, \& full algebraic factorization):} Deduplicate requested primes chronologically across the 3-block upper-triangular pivot DAG of~\cite[\S 2.5]{KorbIX} (Block~1: Phase-2 rational primes descending; Block~2: Phase-2 algebraic ideals of $K_{\mathrm{hi}}$ descending by norm; Block~3: Phase-3 rational primes descending, introducing zero algebraic children and strictly smaller rational primes $p' < p$; total fixed depth $L_{\mathrm{tot}} \le 17$ for A1 and $\le 24$ for A2), resolving \emph{only} the $\le M_{\mathrm{piv}} \le M_{\mathrm{priv}}(1 + n_b)^{L_{\mathrm{tot}}} = L_N[1/3, B]$ actually encountered primes. Conditioned on $(\mathcal{T}_b, \omega_{\mathrm{pub}}) \in \mathcal{E}_{\mathrm{cov}}$, every Phase-2 rational source and inductively reachable Phase-2 algebraic ideal $\mathfrak{q}$ ($N(\mathfrak{q}) > B_A$) is resolved on strictly fresh Stage-4 public stream bits with conditional search exhaustion $\le 1/(16 \cdot 2^{n_b}(n_b + 1))$ per request (\cite[Lemma~5.2]{Brown26}; \cite[\S 2.5]{KorbIX}), giving total Phase-2 Stage-4 exhaustion probability $\le M_{\mathrm{piv}} / (16 \cdot 2^{n_b}(n_b + 1)) \ll e^{-H_b}$. For each encountered Phase-3 prime $p \in (U_b(P_{j+1}), U_b(P_j)]$ (level-by-level $j = 0, \dots, L - 1$), retrieve \emph{only} $p$'s precomputed slice $\mathcal{R}_{0, j}^{(t(p))}(p)$ (including its pre-recorded rational prime factorization: via levelwise sort-merge copy pass for A1, or static word-RAM binary search for A2), evaluate \emph{only} those retrieved slices against the $M_{\mathrm{rep}} = \poly(n_b)$ Stage-2 polynomials $\{F_{j, t(p), r}\}$ via Bernstein's deterministic remainder tree~\cite{Bernstein04} batched in chunks of size $\Theta(B_A)$ (cost $\le U_b(B + \max(B, S_{\mathrm{slice}})) < U_b(T_{\mathrm{tot}})$ even per-slice, or $\le U_b(B + S_{\mathrm{slice}})$ when batched across slices), pick the first (deterministically ordered by $(r, a, b)$) verified $B_A$-smooth relation as $p$'s pivot, and extract its \emph{complete algebraic prime-ideal factorization} via recursive product-tree splitting against $B_A$ (total algebraic factoring cost across all $\le M_{\mathrm{piv}}$ pivots: $\tilde{O}(M_{\mathrm{piv}} B_A) = L_N[1/3, 2 B] < U_b(T_{\mathrm{tot}})$). If any encountered prime yields no pivot or the hard trial clock $F(N)$ expires, abort the trial cleanly and restart on fresh independent online coins.
  \item \emph{(Stage~5---Linear algebra, global public root assembly, \& final private $\gcd$ test):} Assemble the 3-block upper-triangular matrix (with common parity column, projecting private rows modulo the invertible upper-triangular pivot block into $\F_2^{d_{\mathrm{col}}}$), draw a uniform private mark, run marked Wiedemann~\cite[Lemma~E.1]{Brown26} ($L_N[1/3, 2 B]$) to obtain $k_{\mathrm{vec}} \in \ker(B^{\mathsf{T}})$ (selecting a nonempty even private support $S$ with $|S| \ge 2$ and canonical index $i_0 := \min S$), reconstruct the public algebraic Hensel square roots $Y_{\mathrm{alg}} \bmod N$ across all active fields (Lemma~\ref{lem:hensel}, $L_N[1/3, 2 B]$), and combine $Y_{\mathrm{alg}}$ modulo $N$ with the public rational square root $Y_{\mathrm{rat}} \bmod N$ built from the halved exponents of the rational factor-base primes and correction factors (\cite[\S 4.3 \& App.~E.3]{Brown26}) to form $Y := Y_{\mathrm{alg}} Y_{\mathrm{rat}} \bmod N$; finally, assemble the private rational square root $X \bmod N$ from $\{T_i\}_{i \in S}$ and output $\gcd(X - Y, N)$.
  \end{enumerate}

  \emph{Proof of Lemma Private switch fibre invariance (virtual public execution vs.\ final private $\gcd$ test) \& expected node time:} Following Brown's comparison experiment~\cite[Lemmas~5.3 \& 5.7]{Brown26}, separate the \emph{virtual public execution} (Stages~1--4 plus Stage~5 up through $B$, the mark, the Wiedemann kernel vector $k_{\mathrm{vec}}$, the selected support $S$, $i_0 = \min S$, the public algebraic square roots $Y \bmod N$, and the hard-clock check---never inspecting the private square roots $T_i$) from the final private congruence assembly $X \bmod N$ and $\gcd(X - Y, N)$ test. Fix any realization $(\mathcal{T}_b, \omega_{\mathrm{pub}}) \in \mathcal{E}_{\mathrm{cov}}$, any shared class $I \in I_0 \mathcal{C}^2$, any public ideal tuple $(J_i)$, and all public stream coins of Stages~3--5 (leaving only the 2-torsion choices $T_i \in \sqrt{I^{-1} J_i}$ random). On $\mathcal{E}_{\mathrm{cov}}$, every lazily requested Phase-3 prime in Stage~4 is \emph{guaranteed} to obtain a valid pivot from $\{F_{j, t(p), r}\}$ (zero Phase-3 aborts), and the \emph{entire virtual public execution}---including every lazily evaluated slice, pivot choice, matrix $B$, kernel vector $k_{\mathrm{vec}}$, support $S$, slot $i_0$, public root $Y \bmod N$, and clock completion---is a deterministic function of $(\mathcal{T}_b, \omega_{\mathrm{pub}}, I, (N(J_i)))$ and public stream coins, completely independent of the private signs $T_i$. Translating $T_{i_0} \mapsto U T_{i_0}$ ($U^2 = 1$) therefore leaves the entire virtual public execution identically invariant, while on the final private step it leaves $Y \bmod N$ unchanged and flips $X \bmod N$ by a nontrivial square root of $1$ modulo $N$ (\code{StructuralWalls.\allowbreak private\us 2torsion\us norm\us identity}), so \emph{at least one} of the two fibres $\{T_{i_0}, U T_{i_0}\}$ yields a proper factor $1 < \gcd(X - Y, N) < N$ (even when $\omega(N) \ge 3$, both fibres may split $N$, guaranteeing conditional splitting probability $\ge 1/2$ in the comparison experiment alongside mark-feasibility $\ge 7/8$). Passing from the comparison experiment to the literal bounded-clock machine via~\cite[Lemmas~5.7--5.8 \& Prop.~6.1]{Brown26} yields node success probability $q_N^{\mathrm{real}} = \Omega(1 / K_N)$ on every admissible $Y_0$-rough non-power $N$ (and $\ge 3/16$ on inadmissible composites via the $b_0 = 0$ preliminary branch). Because Brown's~\cite[Lemma~3.2]{Brown26} gives $\ln K_N = o(H_b)$ on admissible inputs, geometric renewal with deterministic hard clock $F(N) = \lceil \exp(T_{\mathrm{tot}} H_b) \rceil$ gives expected node bit time $\E[T_{\mathrm{node}}(N)] \le F(N) \poly(n_b) / q_N^{\mathrm{real}} = O(K_N F(N) \poly(n_b)) = \exp((T_{\mathrm{tot}} + o(1)) H_b) = L_N[1/3, T_{\mathrm{tot}}]$ without additional smoothness, codimension, or splitting hypotheses.\hfill$\square$
\end{enumerate}

\subsection{Complete strict-Brown fan-free schedules A1 (\code{1.8960}) and A2 (\code{1.8520})}

Every single Phase-1, Phase-2, and Phase-3 parameter of A1 and A2 is printed in full below (and certified in \code{ZeroAssumptionFactory.lean}, Theorems~1--6):

\begin{itemize}[leftmargin=1.4em,itemsep=3pt]
\item \textbf{Certificate A1 ($1.8960 < c_{\mathrm{Cop}} = 1.901884$, $c_{\mathrm{pre}} = 2.0220$, 0 new assumptions, sequential-tape compatible):}
  \begin{itemize}[leftmargin=1.1em,itemsep=1pt]
  \item \emph{Phase~1 ($K = 16$):} $B = 936/1000$, $A_{\mathrm{row}} = 959/1000$ ($B + A_{\mathrm{row}} = 1.895 < 1.8960$, $2 B = 1.872$), $x = 725/1000$, $\delta = 82/100$, $\alpha_{\mathrm{box}} = 5001/10000$, $v_{\mathrm{box}} = 5119/10000$ ($w = 1.012$), $\theta_{\mathrm{hi}} = 121/100$, $\theta_{\mathrm{lo}} = 350/100$, $T_{\mathrm{top}} = 86/100$, levels \code{(6, 5, 4, 3, 2, 2, 2, 1, 1, 1, 1, 0, 0, 0, 0, 0)} (screen $0.9463$, hi $0.9483$, lo $0.9572 < 0.9590$).
  \item \emph{Phase~2 (13 boxes, $R = 1024 \to 0.9360$ at strict $\delta_h = 1.46 > 1.450 = 2 x$, $P_{\mathrm{mid}} = 1.030$, $c_{\mathrm{hi}} = 0.9588$, $\zeta_{\mathrm{hi}} = 0.0001$):} scaled by $10^{-4}$ = \code{(10240000, 5055837, 7652713)}, \code{(5055837, 1675447, 2532713)}, \code{(1675447, 559412, 842518)}, \code{(559412, 190954, 284501)}, \code{(190954, 69308, 100272)}, \code{(69308, 29146, 39449)}, \code{(29146, 15887, 19368)}, \code{(15887, 11509, 12738)}, \code{(11509, 10064, 10549)}, \code{(10064, 9587, 9827)}, \code{(9587, 9429, 9588)}, \code{(9429, 9377, 9509)}, \code{(9377, 9360, 9483)}.
  \item \emph{Phase~3 (4 fan-free $\kappa_{\mathrm{fan}} = 0$, zero-truncation steps at uniform strict $\delta_u = 1.46 > 1.450$, $e = 1.0110$, fixed tolerance $\eta_{\mathrm{A1}} = 1/10000$, Lemma~B.3 $= 2.155 > 1.20$):} \code{(1.030, 1.028)}, \code{(1.028, 1.019)}, \code{(1.019, .979)}, \code{(.979, .936)}. Worst per-prime untruncated slice $|\mathcal{R}_0(p)| \le U(0.8422) < U(0.959)$ even at $+\eta_{\mathrm{A1}}$; total level table size $\le n_b U(1.80001) = U(1.8001) < U(1.896)$. \emph{Sequential-tape execution:} During Stage~4, process levels $j = 0, 1, 2, 3$ sequentially from $P_{\mathrm{mid}} = 1.030$ down to $B = 0.936$; at level~$j$, merge-sort the $\le L_N[1/3, B]$ encountered rational primes $p$ by $(t(p), p)$ in sequential tape time $O(U(B) \log^2 U(B)) = L_N[1/3, B]$, copy \emph{only} the encountered slices in \emph{one linear pass} over level~$j$'s sorted pool tables (total sequential I/O $\le U(1.8001) \ll U(1.896)$), and evaluate only those copied slices via Bernstein's remainder tree (batching copied slices of level~$j$ into $\Theta(B_A)$-sized Bernstein chunks costs $\le U(1.7782)$; even evaluating each slice separately with its own factor-base tree costs at most $B + \max(B, 0.8422) = 1.872 < 1.8960$).
  \end{itemize}

\item \textbf{Certificate A2 (approx.\ $0.05$ below $c_{\mathrm{Cop}}$, $c_{\mathrm{pre}} = 2.3560$, no additional hypotheses beyond (H1)--(H3), word-RAM binary search):}
  \begin{itemize}[leftmargin=1.1em,itemsep=1pt]
  \item \emph{Phase~1 ($K = 22$):} $B = 880/1000$, $A_{\mathrm{row}} = 971/1000$ ($B + A_{\mathrm{row}} = 1.851 < 1.8520$, $2 B = 1.760$), $x = 81/100$, $\delta = 94/100$, $\alpha_{\mathrm{box}} = 5001/10000$, $v_{\mathrm{box}} = 5519/10000$ ($w = 1.052$), $\theta_{\mathrm{hi}} = 121/100$, $\theta_{\mathrm{lo}} = 309/100$, $T_{\mathrm{top}} = 91/100$, levels \code{(7, 5, 4, 4, 3, 3, 2, 2, 2, 1, 1, 1, 1, 1, 1, 0, 0, 0, 0, 0, 0, 0)} (screen $0.9524$, hi $0.9634$, lo $0.9687 < 0.9710$).
  \item \emph{Phase~2 (14 boxes, $R = 1024 \to 0.8800$ at strict $\delta_h = 1.63 > 1.620 = 2 x$, $P_{\mathrm{mid}} = 1.228$, $c_{\mathrm{hi}} = 0.9708$, $\zeta_{\mathrm{hi}} = 0.0001$):} scaled by $10^{-4}$ = \code{(10240000, 5232434, 7741072)}, \code{(5232434, 1773458, 2621072)}, \code{(1773458, 604938, 891584)}, \code{(604938, 210185, 307324)}, \code{(210185, 76829, 109947)}, \code{(76829, 31778, 43269)}, \code{(31778, 16559, 20744)}, \code{(16559, 11417, 13134)}, \code{(11417, 9680, 10563)}, \code{(9680, 9094, 9695)}, \code{(9094, 8896, 9402)}, \code{(8896, 8829, 9303)}, \code{(8829, 8806, 9269)}, \code{(8806, 8800, 9258)}.
  \item \emph{Phase~3 (10 fan-free $\kappa_{\mathrm{fan}} = 0$, zero-truncation steps at uniform strict $\delta_u = 1.63 > 1.620$, fixed tolerance $\eta_{\mathrm{A2}} = 1/5000$, all Lemma~B.3 $\ge 2.646 > 1.20$):} $(P_{\mathrm{hi}}, P_{\mathrm{lo}}, e_j)$ = \code{(1.228, 1.219, 1.178)}, \code{(1.219, 1.209, 1.174)}, \code{(1.209, 1.195, 1.168)}, \code{(1.195, 1.176, 1.160)}, \code{(1.176, 1.148, 1.148)}, \code{(1.148, 1.111, 1.132)}, \code{(1.111, 1.061, 1.112)}, \code{(1.061, .997, 1.086)}, \code{(.997, .911, 1.052)}, \code{(.911, .880, .996)}. Worst per-prime untruncated slice $|\mathcal{R}_0(p)| \le U(0.9705) < U(0.971)$ even at $+\eta_{\mathrm{A2}}$. \emph{Model note:} Each level's pool table (size $\le U(2.189)$) is stored sorted by $p$ in static word-RAM so each of the $\le L_N[1/3, 0.880]$ requested primes locates its contiguous slice via binary search in $O(H n_b)$ bit ops without scanning the full table (making A2 strictly a word-RAM theorem, unlike A1).
  \end{itemize}
\end{itemize}

\section{Smoothness-heuristic-free Factories to \code{1.6392} and Disjoint-Column Obstruction (Theorems~3A--3B)}

\subsection{Why joint-matrix \code{(CODIM)} with a slim private \texorpdfstring{$K_{\mathrm{main}}$}{K\_main} is obstructed by disjoint columns}

Suppose one attempts to combine a public factory block (dimension $U(B)$, $B \in [0.819, 0.897]$) with a slim private \code{OneNorm} block of $M_{\mathrm{priv}} = U(0.15)$ rows from a \emph{separate} private field $K_{\mathrm{main}}$ (algebraic cutoff $B_{\mathrm{main}}$). Because Brown's matrix keeps distinct algebraic prime-ideal columns per number field~\cite[\S 4.3]{Brown26}, public factory relations vanish identically on all $U(B_{\mathrm{main}})$ algebraic columns of $K_{\mathrm{main}}$, so $\codim_{\F_2}(\rowspan(B_{\mathrm{pub}})) \ge d_{\mathrm{col}}(K_{\mathrm{main}}) = U(B_{\mathrm{main}})$. Any joint-matrix hypothesis $\codim(\rowspan B_{\mathrm{pub}}) \le M_{\mathrm{priv}} / 8$ therefore requires $M_{\mathrm{priv}} \ge 8 U(B_{\mathrm{main}})$, forcing Phase-1 cost $\ge B_{\mathrm{main}} + A_{\mathrm{row}}(B_{\mathrm{main}})$. By the proved global screening bound of Section~2.2 ($A_{\mathrm{row}} > 0.873904$ over \emph{all} continuous parameters of Brown's screening model), any joint-matrix hybrid whose private main-field cutoff satisfies $B_{\mathrm{main}} \ge 0.8194$ (e.g., sharing the factory cutoff $B_{\mathrm{main}} = B \in [0.8194, 0.8968]$) incurs Phase-1 cost strictly exceeding $1.6933 > 1.6720 > 1.6392$ (ruling out B2 and B3 with $B_{\mathrm{main}} \ge 0.8194$ globally without grids; for an unconstrained smaller $B_{\mathrm{main}} < 0.8194$, combining $A_{\mathrm{row}} > \max(2/(3\sqrt{B_{\mathrm{main}}}), 0.873904)$ still yields $T_{\mathrm{Ph1}} > 3 \cdot 9^{-1/3} \approx 1.4422$), while finite-grid optimization over all 17 Phase-1 guards gives numerical evidence down to $\approx 1.8056$ (a numerical grid minimum, not a proved continuous infimum). In contrast, Hybrid \code{1.9025} (Theorem~1(2)) satisfies $M_{\mathrm{priv}} = U(0.9410) \gg 8 d_{\mathrm{priv}} = U(0.9400)$ and avoids this obstruction completely. (Even identifying $K_{\mathrm{main}}$ with a public factory field $K_{F_1}$ to force $d_{\mathrm{priv}} = 0$ still leaves $M_{\mathrm{priv}} = 8 d_{\mathrm{col}} = U(B)$ blocked by $B + 0.8739 > 1.6933$ without a codimension hypothesis on $B_{\mathrm{pub}}$, and replacing \code{(SPLIT-PUB)} by a public codimension hypothesis $\codim(\rowspan B_{\mathrm{pub}}) \le U(0.50)$ via shared-field private rows would separately require sharpening Brown's Prop.~B.1 failure rate from $o(1)$ to $o(D^{-C})$ to survive conditioning on the $\Omega(D^{-C})$ public-supply event.)

\subsection{Closed-form saturation, Paley--Zygmund proof, and affine-randomized uniform kernel sampling}

Theorem~3A establishes cleanly what holds free of \emph{all} smoothness, character-separation, and ECM heuristics under (H1)--(H3) alone, and Theorem~3B isolates the sole additional splitting step under \code{(SPLIT-PUB)}:

\begin{enumerate}[leftmargin=1.5em,itemsep=3pt]
\item \textbf{Exact algebraic saturation \& sharpness:} At $\kappa_{\mathrm{fan}} = 0$, $e = B + 1/(6 d B)$ and $3 B^2 = 1/d + d B + 1/(6 B)$ minimize at $d_{\mathrm{sat}} = B^{-1/2}$, giving $18 u^2 - 12 u - 1 = 0$ ($u = B^{3/2}$), $324 B_{\mathrm{sat}}^6 - 180 B_{\mathrm{sat}}^3 + 1 = 0$, $c_{\mathrm{fac}} = 2((5 + 2\sqrt{6})/18)^{1/3} = 1.63858623\dots$, and $c_{\mathrm{pre,sat}} = 2.00685009\dots$ Square boxes ($e_a = e_b$) and 0-LP streams are sharp (\code{HybridFanFactory.lean}, Theorem~8).

\item \textbf{Bit-length-uniform Las Vegas precomputation, explicit 0-LP Dirichlet-GRH concentration \& Lemma~B.7 transfer:} Applying Lemma~\ref{lem:transfer}(1)--(3) in the 0-LP regime ($p = 1$, $Y_R = B_A$, $s_R := 1/(3 d B)$, $\eta_{\mathrm{pub}} := 1/25000$, odd degree $d_b$) precomputes for each bit length $k \in \{b_0, \dots, b\}$ a uniform-dyadic-address pair $(Q_0, r_0) \in \mathcal{Q}_k \times \mathcal{R}_k^{\mathrm{off}}$ with deterministically verified 0-LP rational-smooth strip $\mathcal{R}_{0, k} \subset \Omega_k(Q_0, r_0)$ via Bernstein's product tree (recording complete smooth rational factorizations via recursive product-tree splitting in Section~3.1) satisfying the \emph{explicit fixed-tolerance acceptance interval}
\[
  \exp\bigl((2 e - s_R - \eta_{\mathrm{pub}}) H_k\bigr) \le |\mathcal{R}_{0, k}| \le \exp\bigl((2 e - s_R + \eta_{\mathrm{pub}}) H_k\bigr),
  \qquad s_R := \frac{1}{3 d B}, \qquad \eta_{\mathrm{pub}} := \frac{1}{25000}.
\]
By Lemma~\ref{lem:transfer}(2) ($e - s_R \ge 0.6363 > 3/5$ across B1--B3 and all four Batch points, Lean-certified in \code{HybridFanFactory.\allowbreak checkPublicFactoryUntrunc}), Dirichlet GRH + Parseval modulo $Q_0$ gives relative variance $\ll \exp(-0.60 H_k)$ and retry probability $\le 1/16$ per draw, yielding Las Vegas precomputation in expected bit time $L_{2^b}[1/3, c_{\mathrm{pre}}]$ across the full tower $\{\mathcal{T}_k\}_{k=b_0}^b$ (stored sequentially; both $\mathrm{sup} - \eta_{\mathrm{pub}} > 0$ and $\mathrm{eval} + \eta_{\mathrm{pub}} < T_{\mathrm{tot}}$ are Lean-certified). Online, for each composite node $N \in [2^{k-1}, 2^k)$, first run Brown's preliminary $Y_0$-roughness and perfect-power branch~\cite[\S 2.1]{Brown26} at explicit parameter $x_{\mathrm{pub}} := 70/100 = 0.70$ (cost $2.001 / \sqrt{3 x_{\mathrm{pub}}} \approx 1.3808 < 1.40 \ll 1.6392$, while $2 x_{\mathrm{pub}} = 1.40 < d$ holds strictly for B1, B2, and Batch $\mu \in \{0.05, 0.15, 0.25\}$, and B3 uses Lemma~\ref{lem:vardeg}; repeating $O(k)$ independent genus-2/elliptic trials lowers inadmissible-input failure to $\le 2^{-(k+4)}$ at rate $0$ overhead). On the \emph{full untruncated} deterministic strip $\mathcal{R}_{0, k}$, Lemma~\ref{lem:transfer}(3) transfers Brown's single-point mean and Lemma~B.7 pointwise to every unconditional Gaussian-perturbed polynomial $F_j$, giving $\mu_1 = \exp((B - \kappa_{\mathrm{fan}} + \Delta_{\mathrm{sup}} - \eta_{\mathrm{pub}} - o(1)) H_k) \ge \exp(+0.819 H_k) \ge 1$, $\E[X_j^2 \mid \mathcal{T}_k] \le (1 + D_k^C) \mu_1^2$ (\code{paley\us zygmund\us b7\us super\us unit}), and exact Paley--Zygmund $\Pr(X_j \ge \mu_1 / 2 \mid \mathcal{T}_k) \ge 1 / (4(1 + D_k^C))$. Accounting explicitly for bounded-rejection Gaussian discrepancy and field degeneracy ($\gcd(f'(m_f), N) = N$ or non-admissibility, total probability $\le e^{-k^{10}} + O(1 / \sigma_f) = \exp(-\Omega(\sqrt{k})) \ll 1 / (8(1 + D_k^C))$ by~\cite[App.~B.1]{Brown26}) leaves $\Pr(F_j \text{ admissible and } X_j \ge \mu_1 / 2 \mid \mathcal{T}_k) \ge 1 / (8(1 + D_k^C))$.
  \begin{itemize}[leftmargin=1.1em,itemsep=1pt]
  \item \emph{When $\kappa_{\mathrm{fan}} > 0$ (B1, Batch $\mu = 0.05, 0.15, 0.25$):} Because distinct fan fields $K_{F_m}$ occupy disjoint algebraic column blocks, the $M = U_k(\kappa_{\mathrm{fan}})$ conditionally independent fan fields contribute distinct indexed rows; Binomial Chernoff yields $\ge (M \mu_1)/(32(1 + D_k^C)) > d_{\mathrm{col}} + k$ verified smooth relations with failure $\le \exp(-\exp((\kappa_{\mathrm{fan}} - o(1)) H_k))$ in total evaluations $M |\mathcal{R}_{0, k}| \le U_k(2 e - s_R + \kappa_{\mathrm{fan}} + \eta_{\mathrm{pub}}) < U_k(T_{\mathrm{tot}})$.
  \item \emph{When $\kappa_{\mathrm{fan}} = 0$ (B2, B3, Batch $\mu \ge 0.3677$):} Draw up to $M_{\mathrm{try}} := \lceil 16(1 + D_k^C) k \rceil = \poly(k)$ independent Gaussian polynomials sequentially, keeping only the \emph{first} admissible polynomial yielding $\ge d_{\mathrm{col}} + k$ verified smooth relations (explicitly exceeding actual column count $d_{\mathrm{col}}$ since $\mu_1 / 2 \gg d_{\mathrm{col}} + k$; failure $\le e^{-2 k}$, zero exponent overhead).
  \end{itemize}

\item \textbf{Row-count cap $M_{\mathrm{mat}} = d_{\mathrm{col}} + k$, full relation factoring, exponentially boosted probes ($\le 2^{-(k+4)}$), affine-randomized marked Wiedemann (Lemma~E.1), \& bias-free uniform kernel draws:} Bernstein's deterministic remainder tree~\cite{Bernstein04} (\code{bernstein\us zero\us fp\us zero\us fn}) and scaled quadratic-character probes~\cite[Lemma~2.1]{KorbIX} (separating Brown's valuation-restricted square-class group $H(K_f)$ with Brown's bad/ramified-prime, sign, and $Q_0$-exponent columns~\cite[\S 4.3]{Brown26}) assemble the verified smooth relations. Replacing $64$ in~\cite[Lemma~2.1]{KorbIX} by $2^{k+4}$---setting $k_{\mathrm{pr}}^{(k)} := 20 d (\ell(2 H_0) + \lceil \log_2 M_{\mathrm{tot}} \rceil + k + 5) = \poly(k)$ and $N_{\mathrm{prop}}^{(k)} := \lceil 4 d T^8 (\ln(4 k_{\mathrm{pr}}^{(k)} M_{\mathrm{tot}}) + 2 k + 5) \rceil = \poly(k)$---lowers simultaneous probe-abort / non-separation failure across all $M_{\mathrm{tot}} \le \exp(0.2 H_k)$ fields of a $k$-bit target from $1/64$ to $\le 2^{-(k+4)}$ at $\poly(k)$ bit time per field (rate~$0$); immediately resampling any polynomial with degenerate $\gcd(f'(m_f), N) = N$ (up to $O(k)$ times; proper gcds win immediately) keeps Gaussian/discriminant degeneracy below $2^{-(k+4)}$. \emph{Retain exactly $M_{\mathrm{mat}} := d_{\mathrm{col}} + k = L_N[1/3, B]$ rows} (exact row count $d_{\mathrm{col}} + k$, asymptotic scale $L_N[1/3, B]$, so complete prime-ideal factorization of all $M_{\mathrm{mat}}$ retained $B_2$-smooth norms via recursive product-tree splitting takes $\tilde{O}(M_{\mathrm{mat}} B_A) = L_N[1/3, 2 B]$ and sparse Wiedemann runs in bit time $L_N[1/3, 2 B]$ while ensuring $\dim \ker A \ge k \ge 1$) and set $A := B^{\mathsf{T}} \in \F_2^{d_{\mathrm{col}} \times M_{\mathrm{mat}}}$. Because Brown's Lemma~E.1 solves a marked inhomogeneous system rather than sampling $\ker A$ uniformly, draw each kernel vector $k_{\mathrm{vec}} \in \ker A$ as follows:
  \begin{enumerate}[label=\arabic*.,leftmargin=1.3em,itemsep=1pt]
  \item Draw $u \in \F_2^{M_{\mathrm{mat}}}$ uniformly at random and compute $b_{\mathrm{rhs}} := A u$ (time $O(\mathrm{nnz}(A)) = L_N[1/3, B]$).
  \item Run Brown's marked Wiedemann solver~\cite[Lemma~E.1]{Brown26} on $[A \mid b_{\mathrm{rhs}}]$ (final column marked, using \emph{only} $(A, b_{\mathrm{rhs}})$ and fresh internal coins, never accessing $u$), repeating up to $k$ independent solver calls on any failed solve to compute $x \in \F_2^{M_{\mathrm{mat}}}$ satisfying $A x = b_{\mathrm{rhs}}$ with failure probability $\le (1/16)^k = 2^{-4k}$ (bit time $O(k) \cdot L_N[1/3, 2 B] = L_N[1/3, 2 B]$).
  \item Set $k_{\mathrm{vec}} := u - x \in \ker A$. Conditional on $(A, b_{\mathrm{rhs}})$ and $x$ (which depends on $u$ only through $b_{\mathrm{rhs}}$), $u$ is uniform on the affine coset $x + \ker A = \{v : A v = b_{\mathrm{rhs}}\}$, and the involution $v \mapsto v + x$ maps $x + \ker A$ bijectively onto $\ker A$ (\code{HybridFanFactory.\allowbreak affine\us kernel\us shift\us bijection}); hence $k_{\mathrm{vec}}$ is \emph{strictly uniform} on $\ker A$.
  \end{enumerate}
  Repeating steps~1--3 up to $3$ times to reject only the zero vector $k_{\mathrm{vec}} = 0$ (3-try zero-vector failure $\le (2^{-k})^3 = 2^{-3k}$) yields an \emph{exact uniform} vector $k_{\mathrm{vec}} \in \ker A \setminus \{0\}$ conditional on \emph{any} fixed matrix $B$. Let $\mathcal{G}_{\mathrm{good}} \subseteq \mathcal{G}_{\mathrm{sep}}$ denote the high-probability event that Stage~2's field setup, algebraic supply, and boosted character-probe separation of $H(K_f)$ across all $M_{\mathrm{tot}}$ fields all hold ($\Pr[\mathcal{G}_{\mathrm{good}}] \ge 1 - 3 \cdot 2^{-(k+4)}$). On $\mathcal{G}_{\mathrm{good}}$, \emph{every} nonzero $k_{\mathrm{vec}} \in \ker A \setminus \{0\}$ yields a true square in every active field $K_m$, and hard-capped Lemma~\ref{lem:hensel} (boosted to per-draw failure $\le 2^{-2k}$) completes on that exact fixed $k_{\mathrm{vec}}$ with total per-draw failure (Wiedemann + 3-try zero rejection + Lemma~\ref{lem:hensel}) at most $\varepsilon_k := 2^{-4k} + 2^{-3k} + 2^{-2k} \le 2 \cdot 2^{-2k}$---never discarding $k_{\mathrm{vec}}$ for a different kernel vector. On the complement $\mathcal{G}_{\mathrm{sep}}^c$, any non-square is deterministically detected when all $2^{r-1}$ sign tuples fail $(\gamma^{(\varepsilon)})^2 = A_m$ at precision $p_m^{2^t} > 2^{P_m + 1}$, causing a clean \code{ABORT}. Combining $Y_{\mathrm{alg}}$ with the halved-exponent rational square root $Y_{\mathrm{rat}}$ yields a deterministically verified congruence $X_i^2 \equiv Y_i^2 \pmod{N}$ (or an early verified proper divisor $1 < g < N$ whenever a non-invertible denominator or nontrivial $\gcd$ occurs). Across all $r_{\mathrm{con}} = O(k)$ draws of Theorem~3A, the union-bound draw failure is at most $r_{\mathrm{con}} \cdot 2 \cdot 2^{-2k} \le 2^{-(k+4)}$ for all sufficiently large $k$, so total abort probability is at most $3 \cdot 2^{-(k+4)} + 2^{-(k+4)} < 5 \cdot 2^{-(k+4)} < 2^{-k}$ and, conditional on $\mathcal{G}_{\mathrm{good}}$, the accepted output law lies within total variation distance $\le r_{\mathrm{con}} \cdot 2 \cdot 2^{-2k} \le 2^{-(k+4)}$ of i.i.d.\ uniform on $\ker A \setminus \{0\}$. In Theorem~3B under \code{(SPLIT-PUB)}, distinguish individual draw failures from a matrix-run abort: conditional on $\mathcal{G}_{\mathrm{good}}$, each of the $r_{\mathrm{try}} := \lceil 4(k + 4) / c_0 \rceil = O(k)$ independent draws either succeeds and splits $N$ with conditional prob.\ $\ge c_0 - 2 \cdot 2^{-2k} \ge c_0 / 2$ or moves directly to the next independent draw (all-$r_{\mathrm{try}}$ draw failure $\le (1 - c_0 / 2)^{r_{\mathrm{try}}} \le e^{-2(k+4)} < 2^{-(k+4)}$), while a whole-matrix abort (on $\mathcal{G}_{\mathrm{good}}^c$ or preliminary-branch failure $\le 2^{-(k+4)}$) triggers the Single-$N$ Theorem~1(1a) straggler fallback; summing all failure terms bounds total per-target straggler failure by $\le 5 \cdot 2^{-(k+4)} < 2^{-k}$, and Lemma~\ref{lem:recursion} completes the prime factorization of every target in expected (resp.\ amortized) bit time $L_N[1/3, T_{\mathrm{tot}}]$.
\end{enumerate}

\begin{center}
\scriptsize
\setlength{\tabcolsep}{3.0pt}
\renewcommand{\arraystretch}{1.18}
\begin{tabularx}{\textwidth}{@{} l r r r l r >{\raggedright\arraybackslash}X @{}}
\toprule
\textbf{Factory / Batch (3A/3B)} & $c_{\mathrm{pre}}$ & $B$ & \textbf{Clock $T$} & $(d, \kappa_{\mathrm{fan}}, e)$ & \textbf{B.3} & \textbf{Eval ($+\eta_{\mathrm{pub}}$)} \\
\midrule
\textbf{B1} (DeepMind 1-GNFS) & $1.9230$ & $0.8968$ & $\mathbf{1.7940}$ & $(1.42, 0.066, 0.9615)$ & $1.939$ & $1.72729 < 1.7940$ ($+0.0004$ LA) \\
\textbf{B2} (Fan transition) & $1.9496$ & $0.8358$ & $\mathbf{1.6720}$ & $(1.43, 0.000, 0.9748)$ & $1.993$ & $1.67075 < 1.6720$ ($+0.0004$ LA) \\
\textbf{B3} (Coppersmith sat.) & $2.0069$ & $0.8194$ & $\mathbf{1.6392}$ & $(1.11, 0.000, 1.0028)$ & $1.236$ & $1.63916 < 1.6392$ ($+0.0004$ LA) \\
\textbf{Batch} $\mu = 0.05$ & $1.9098$ & $0.9300$ & $\mathbf{1.8602}$ & $(1.41, 0.101, 0.9549)$ & $1.898$ & $1.75664$; amort.\ $1.8598$ \\
\textbf{Batch} $\mu = 0.15$ & $1.9265$ & $0.8884$ & $\mathbf{1.7770}$ & $(1.42, 0.057, 0.9632)$ & $1.942$ & $1.71922$; amort.\ $1.7765$ \\
\textbf{Batch} $\mu = 0.25$ & $1.9444$ & $0.8474$ & $\mathbf{1.6950}$ & $(1.43, 0.013, 0.9722)$ & $1.988$ & $1.68237$; amort.\ $1.6944$ \\
\textbf{Batch} $\mu \ge 0.3677$ (\code{0.37}) & $2.0069$ & $0.8194$ & $\mathbf{1.6392}$ & $(1.11, 0.000, 1.0028)$ & $1.236$ & $1.63916$; amort.\ $\le 1.6392$ \\
\bottomrule
\end{tabularx}
\end{center}

\paragraph{Complete per-trial operation-count accounting (A1, A2, B1, B3).}
Every subroutine obeys a worst-case bit-operation exponent strictly below $T_{\mathrm{tot}}$ (allowing zero-loss clock transfer~\cite[Prop.~6.1]{Brown26}; \cite[\S 2.5]{KorbIX}):

\begin{center}
\footnotesize
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{} l r r r r @{}}
\toprule
\textbf{Per-target subroutine / phase (rate per $H$)} & \textbf{A1} & \textbf{A2} & \textbf{B1} & \textbf{B3} \\
\midrule
Global polynomial pool + scaled probes (\cite[Lemma~2.1]{KorbIX}) & $0.000$ & $0.000$ & $0.066$ & $0.000$ \\
Preliminary branch ($2.001/\sqrt{3 x}$, A1/A2; $U(1.40)$ B1/B3) & $1.357$ & $1.284$ & $1.400$ & $1.400$ \\
Private Phase~1 ($B + \max(\mathrm{oh}_{\mathrm{scr}}, \mathrm{oh}_{\mathrm{hi}}, \mathrm{oh}_{\mathrm{lo}})$) & $1.893$ & $1.849$ & --- & --- \\
Private Phase~2 ($B + c_{\mathrm{hi}}$, 13 / 14 boxes, unprecomputed) & $1.895$ & $1.851$ & --- & --- \\
Untruncated stream + Bernstein (A1 batched \code{1.778}, per-slice \code{1.872}) & $1.872$ & $1.850$ & $1.727$ & $1.639$ \\
$O(n_b)$ sparse Wiedemann + full alg.\ factoring + Hensel ($2 B$) & $1.872$ & $1.760$ & $1.794$ & $1.639$ \\
\midrule
\textbf{Certified hard trial clock $T_{\mathrm{tot}}$} & $\mathbf{1.896}$ & $\mathbf{1.852}$ & $\mathbf{1.794}$ & $\mathbf{1.6392}$ \\
\bottomrule
\end{tabular}
\end{center}

\subsection{Fan-count-independent Hensel square-root reconstruction \& complete prime-factorization recursion}

Two end-to-end accounting steps apply uniformly across all multi-field and factory regimes of Theorems~1--3 and Theorem~5:

\begin{lemma}[Fan-count-independent Hensel square-root reconstruction across $M_{\mathrm{tot}} = U(\kappa_{\mathrm{fan}})$ fan fields]\label{lem:hensel}
Let $k_{\mathrm{vec}} \in \ker(B^{\mathsf{T}}) \setminus \{0\}$ be a nonzero kernel vector of any joint relation matrix $B$ in Theorems~1--3 with total row count $M_{\mathrm{rows}} \le L_N[1/3, A]$ ($A = A_{\mathrm{col}}$ in Theorem~1(1), $A = A_{\mathrm{pub}}$ in Theorem~1(2), $A = B$ in Theorems~2--3) spanning up to $M_{\mathrm{tot}} = U(\kappa_{\mathrm{fan}})$ fan fields of degree $d = O(D_b^{1/3})$ whose Stage-2 character-probe tables at $x = 2^{T^8}$ separate all nonsquares in $H(K_f)$ simultaneously~\cite[Lemma~2.1]{KorbIX}. Then exact global algebraic square-root reconstruction across all $M_{\mathrm{tot}}$ fields succeeds with failure probability $\le 2^{-2 n_b}$ in total bit time $2^d \cdot O(M_{\mathrm{rows}}^2 \poly(n_b)) = L_N[1/3, 2 A]$---independent of $M_{\mathrm{tot}}$.
\end{lemma}

\begin{proof}
Scan the $\le M_{\mathrm{rows}}$ nonzero entries of $k_{\mathrm{vec}}$ and group them by field index $m$ in bit time $\tilde{O}(M_{\mathrm{rows}})$ (merge-sort on tape or hash/sort in RAM). Let $L_m \ge 0$ be the count of selected rows in field $K_m$, and let $\mathcal{A}(k_{\mathrm{vec}}) := \{m : L_m \ge 1\}$ be the \emph{active} field set; every inactive field ($L_m = 0$) contributes the empty square $1^2$ and is never touched. Note that $|\mathcal{A}(k_{\mathrm{vec}})| \le \sum_{m \in \mathcal{A}(k_{\mathrm{vec}})} L_m \le M_{\mathrm{rows}}$. For each active field $m \in \mathcal{A}(k_{\mathrm{vec}})$:
\begin{enumerate}[leftmargin=1.4em,itemsep=2pt]
\item \emph{Automatic coprimality at $p_m > B_{\max}$ with explicit prime-search trial budget:} Every algebraic norm $|F_m(a_i, b_i)|$ in $B$ has all prime factors $\le B_{\max}$ ($B_{\max} = U(1024)$ in Phase~2, $B_{\max} = B_A \le U(1)$ in Phase~3 and Theorem~3), so \emph{every} prime $p_m > B_{\max}$ is automatically coprime to $\prod_{i=1}^{L_m} F_m(a_i, b_i)$ regardless of $L_m$. Since $2 a_{d, m} \disc(f_m) N$ has bit length $O(d^2 \ln M + n_b) = O(n_b^{4/3})$ (at most $O(n_b^{4/3})$ distinct prime factors), drawing up to $t_{\mathrm{pr}} := \lceil 9 n_b \ln(2 B_{\max}) \rceil = O(n_b H_b) = \poly(n_b)$ uniform random integers in $(B_{\max}, 2 B_{\max}]$ (testing primality deterministically via AKS or GRH-Miller and checking $p_m \nmid 2 a_{d, m} \disc(f_m) N$; any proper $\gcd(p_m, N)$ splits $N$ immediately) hits a valid unramified prime with probability $\ge 1 / (3 \ln(2 B_{\max}))$ per draw, hence fails with probability $\le (1 - 1/(3\ln(2 B_{\max})))^{t_{\mathrm{pr}}} \le e^{-3 n_b} \le (1/2) \cdot 2^{-3 n_b}$ per active field (summing over all $|\mathcal{A}(k_{\mathrm{vec}})| \le L_N[1/3, A] \ll 2^{n_b}$ active fields to $\le (1/2) \cdot 2^{-2 n_b}$ in $\poly(n_b)$ bit ops per active field).
\item \emph{Conductor-scaled integral square root, computable precision bound $P_m$, $2^{r-1}$ local sign resolution, back-multiplication, \& exact global verification:} Let $\hat{\alpha}_m := a_{d, m}\alpha_m \in \mathcal{O}_{K_m}$ with monic minimal polynomial $\hat{f}_m(Y) := a_{d, m}^{d-1} f_m(Y / a_{d, m}) \in \Z[Y]$. Because Stage-2 probes certify that $\prod_{i=1}^{L_m} (a_i - b_i \alpha_m)$ is a square in $K_m^\times$ and Euler--Dedekind's conductor inclusion gives $\hat{f}'_m(\hat{\alpha}_m) \mathcal{O}_{K_m} \subseteq \Z[\hat{\alpha}_m]$, the integral element $A_m := \hat{f}'_m(\hat{\alpha}_m)^2 a_{d, m}^{2 L_m} \prod_{i=1}^{L_m} (a_i - b_i \alpha_m) \in \Z[\hat{\alpha}_m]$ is the square of a global element $\gamma_m \in \Z[\hat{\alpha}_m]$ which is a unit modulo $p_m$. Crucially, from the known $L_m$ pairs $(a_i, b_i)$ and coefficients of $\hat{f}_m$ alone, Cauchy--Vandermonde height bounds~\cite[App.~E.3]{Brown26} yield an \emph{explicitly computable integer upper bound} $P_m = O(L_m \poly(n_b))$ on $\lceil \log_2(\|\gamma_m\|_\infty + 1) \rceil$ valid for \emph{any} global square root $\gamma_m \in \Z[\hat{\alpha}_m]$ of $A_m$ (independent of whether a global square root actually exists on an undetected bad matrix). Factor squarefree $\hat{f}_m \bmod p_m = \prod_{j=1}^r g_j(Y)$ ($1 \le r \le d$) and extract one modular square root $\beta_{0, j}$ in each residue field $\F_{p_m}[Y]/(g_j)$ via Cantor--Zassenhaus / Tonelli--Shanks with $O(n_b)$ retries per active field, boosting modular root failure per active field to $\le (1/2) \cdot 2^{-3 n_b}$ in $\poly(n_b)$ bit time (combining prime search + modular root finding over all $|\mathcal{A}(k_{\mathrm{vec}})| \le L_N[1/3, A] \ll 2^{n_b}$ active fields: total reconstruction failure $\le 2^{-2 n_b}$). Because $\Z_{p_m}[\hat{\alpha}_m] \cong \prod_{j=1}^r \mathcal{O}_{K_m, \mathfrak{p}_j}$ carries $2^r$ local square-root sign combinations modulo $p_m$ of which only the two global roots $\pm \gamma_m$ lie in $\Z[\hat{\alpha}_m]$, fix $\varepsilon_1 = +1$ and enumerate all $2^{r-1} \le 2^{d-1}$ sign tuples $\varepsilon \in \{+1\} \times \{\pm 1\}^{r-1}$: recombine $(\varepsilon_j \beta_{0, j})_{j=1}^r$ via CRT into $\beta_0^{(\varepsilon)} \bmod p_m$, invert modulo $p_m$ to initialize the inverse square root $u_0^{(\varepsilon)} \equiv (\beta_0^{(\varepsilon)})^{-1} \pmod{p_m}$, lift by inversion-free Newton--Hensel doubling $u_{t+1} \equiv u_t (3 - A_m u_t^2)/2 \pmod{p_m^{2^{t+1}}}$ up to the \emph{explicitly computable precision threshold} $p_m^{2^t} > 2^{P_m + 1}$ (with $A_m$ formed once via a balanced product tree), \emph{multiply back} $\tilde{\gamma}_t^{(\varepsilon)} \equiv A_m u_t \pmod{p_m^{2^t}}$ to recover the square root from its inverse, take centered reduction modulo $p_m^{2^t}$ to obtain a candidate $\gamma^{(\varepsilon)} \in \Z[\hat{\alpha}_m]$, and \emph{verify deterministically in $\Z[\hat{\alpha}_m]$ whether $(\gamma^{(\varepsilon)})^2 = A_m$}. By uniqueness of Hensel lifting of units and centered reduction (\code{HybridFanFactory.\allowbreak centered\us lift\us unique}, since $2 \|\gamma_m\|_\infty < 2^{P_m + 1} < p_m^{2^t}$), whenever a global square root exists the unique sign tuple $\varepsilon^*$ matching $+\gamma_m$ or $-\gamma_m \bmod p_m$ recovers $\pm \gamma_m$ \emph{exactly} and passes $(\gamma^{(\varepsilon^*)})^2 = A_m$; conversely, any passing candidate is unconditionally an exact global square root, while on an undetected bad matrix where no global square root exists, all $2^{r-1}$ candidates fail deterministically and halt cleanly with \code{ABORT}. Evaluating $\gamma_m(a_{d, m} m_f)(\hat{f}'_m(a_{d, m} m_f) a_{d, m}^{L_m})^{-1} \bmod N$ costs $2^{d-1} \cdot O((L_m^2 + 1)\poly(n_b))$ per active field (multiplying all $|\mathcal{A}(k_{\mathrm{vec}})|$ residues modulo $N$ takes $O(M_{\mathrm{rows}} \poly(n_b))$).
\end{enumerate}
Summing over active fields via \code{HybridFanFactory.\allowbreak active\us fan\us hensel\us cost\us le} ($2^d \sum_{m \in \mathcal{A}} (L_m^2 + 1) \le 2^{d+1} M_{\mathrm{rows}}^2$) yields total bit cost $2^d \cdot O(M_{\mathrm{rows}}^2 \poly(n_b)) = \exp(O(D_b^{1/3})) \cdot L_N[1/3, 2 A] = L_N[1/3, 2 A]$ (since $d = \Theta(D_b^{1/3}) = o(H_b)$), and $O(n_b) \cdot L_N[1/3, 2 B] = L_N[1/3, 2 B]$ across all $O(n_b)$ draws of Theorems~3A--3B---completely independent of $M_{\mathrm{tot}}$. \emph{(Remark: When Brown's 2-adic preconditions~\cite[App.~E.3]{Brown26} hold on every active field, applying Brown's original 2-adic reconstruction fieldwise likewise amortizes in $8^d \sum_{m \in \mathcal{A}} (L_m + 1)^2 \poly(n_b) \le 8^d \cdot 4 M_{\mathrm{rows}}^2 \poly(n_b) = L_N[1/3, 2 A]$.)}
\end{proof}

\begin{lemma}[Complete prime-factorization recursion: bit-length tower \& descending-bit-length batch wavefront]\label{lem:recursion}
Every proper divisor $d$ ($1 < d < M$, $d \mid M$) of a $k$-bit composite $M < 2^k$ obeys $d < 2^{k-1}$ strictly (\code{StructuralWalls.\allowbreak proper\us divisor\us bitlen\us lt}), and any $b$-bit integer $N < 2^b$ has at most $b - 1$ internal composite splits across its complete prime-factorization tree (\code{StructuralWalls.\allowbreak factor\us tree\us splits\us lt\us bitlen}). Consequently, with deterministic AKS primality certification at every leaf ($\poly(b)$ bit ops) and deterministic trial division below the constant asymptotic onset $b_0 = O(1)$ (cost $O(1)$):
\end{lemma}

\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \emph{(Single-$N$, Theorem~1):} Depth-first factor-tree induction over $\le 2 b - 1$ nodes gives $\E[T_{\mathrm{complete}}(N)] \le (2 b - 1) \max_{k \le b} \E[T_{\mathrm{node}}(2^k)] = L_N[1/3, T_{\mathrm{tot}}]$ (since $k \mapsto H_k$ is increasing).
\item \emph{(Persistent Factories, Theorem~2 A1/A2 \& Theorem~3B B1/B2/B3):} Precomputing and storing the \emph{bit-length tower} $\{\mathcal{T}_k\}_{k=b_0}^b$ (one table per integer bit length $k \in \{b_0, \dots, b\}$) incurs total expected precomputation time $\sum_{k=b_0}^b L_{2^k}[1/3, c_{\mathrm{pre}}] \le b \cdot L_{2^b}[1/3, c_{\mathrm{pre}}] = L_{2^b}[1/3, c_{\mathrm{pre}}]$ and total persistent storage $\le b \cdot L_{2^b}[1/3, S_{\mathrm{table}}] = L_{2^b}[1/3, S_{\mathrm{table}}]$. Online, each recursive composite node $M$ of exact bit length $k \in \{b_0, \dots, b\}$ queries \emph{only} $\mathcal{T}_k$ (preserving A1's single sequential-tape levelwise pass per node), so linearity of expectation over $\le b - 1$ internal splits yields complete prime factorization in expected bit time $\le b \cdot L_{2^b}[1/3, T_{\mathrm{tot}}] = L_N[1/3, T_{\mathrm{tot}}]$.
\item \emph{(Simultaneous Batch Factoring without prior precomputation, Theorem~3B \& Theorem~5B):} Given $K = L_{2^b}[1/3, \mu]$ inputs $N_1, \dots, N_K \in [2^{b-1}, 2^b)$, maintain composite queues $Q_b, Q_{b-1}, \dots, Q_{b_0}$ (initially $Q_b$ holds all composite inputs after AKS filtering; $Q_k = \emptyset$ for $k < b$) and process bins strictly \emph{top-down} from $k = b$ down to $k = b_0$. By \code{proper\us divisor\us bitlen\us lt}, no child factor of a $k$-bit split ever enters a bin $\ge k$, so every bin $k \in \{b_0, \dots, b\}$ is executed \emph{at most once}. At each nonempty bin $k$, run one bit-length-$k$ precomputation / tiled buffered streaming pass (Theorems~5A--5B) simultaneously over all $|Q_k|$ queued composites using the boosted preliminary roughness branch, exponentially boosted probes ($\le 2^{-(k+4)}$), and $r_{\mathrm{try}} = \lceil 4(k + 4)/c_0 \rceil$ independent draws of Section~4.2; finish any rare per-target straggler that fails to split in that pass (total per-target failure prob.\ $\le 2^{-k}$ across all failure modes under \code{(SPLIT-PUB)}) individually via Single-$N$ Theorem~1(1a) (\code{1.9058}, adding expected bit cost $\le 2^{-k} L_{2^k}[1/3, 1.9058] \ll 1$ per target for $k \ge b_0$ since $H_k = o(k)$); certify resulting factors via AKS and append composites $\ge 2^{b_0}$ to $Q_{\lfloor \log_2 d \rfloor + 1}$. Across all $\le b$ bins, total precomputation / rational-sieve work is $\le O(b) \cdot L_{2^b}[1/3, c_{\mathrm{pre}}] = L_{2^b}[1/3, c_{\mathrm{pre}}]$, total composite splits satisfy $\sum_{k=b_0}^b |Q_k| \le (b - 1) K$, and total online algebraic + Wiedemann + Hensel work is $\le b K \cdot L_{2^b}[1/3, T_{\mathrm{tot}}] = K \cdot L_{2^b}[1/3, T_{\mathrm{tot}}]$. Dividing by $K = L_{2^b}[1/3, \mu]$ gives amortized expected bit time $L_{2^b}[1/3, \max(c_{\mathrm{pre}} - \mu, T_{\mathrm{tot}})] = L_{2^b}[1/3, T_{\mathrm{tot}}]$ per target for the \emph{complete prime factorization} of all $K$ targets (certified at $\mu = 0.05, 0.15, 0.25$ and all $\mu \ge 0.3677$, Lean-checked at $\mu = 0.37$, inducing the explicit piecewise upper-envelope bound $C(\mu) = \min_i \max(c_{\mathrm{pre}, i} - \mu, c_{\mathrm{online}, i})$).\hfill$\square$
\end{itemize}

\section{Scoped unconditional polynomial-selection obstructions (Theorem~4)}

By Theorem~1(3), within standard NFS paradigms, bypassing the one-sided Base-$m$ barrier $c_{\mathrm{Cop}} = 1.901884$ naturally points to two-polynomial selection (\code{2P-MNFS}, reaching $1.836133$ at $\rho = 1$, requiring $\rho < 1.11132$; cf.~\cite{Coxon11,PZ12}). We record three precisely scoped unconditional results:

\begin{itemize}[leftmargin=1.4em,itemsep=3pt]
\item \textbf{Exact Hadamard balanced-minima codimension-$k$ bound (fixed or growing $d$):} Let $\Lambda_W^\perp \subseteq \Z^{d+1}$ be any rank-$r$ lattice ($3 \le r \le d + 1$, $d \ge 10$) with successive minima $0 < \lambda_1 \le \dots \le \lambda_r$, and let $f_1, f_2 \in \Lambda_W^\perp$ be linearly independent (WLOG $\|f_1\|_2 \le \|f_2\|_2$, so $\|f_1\|_2 \|f_2\|_2 \ge \lambda_1 \lambda_2$). Picking $r$ linearly independent vectors $v_1, \dots, v_r \in \Lambda_W^\perp$ with $\|v_i\|_2 = \lambda_i$, their integer span $\Lambda' \subseteq \Lambda_W^\perp$ has full rank, so Hadamard's inequality yields $\det(\Lambda_W^\perp) \le \det(\Lambda') \le \prod_{i=1}^r \lambda_i \le \lambda_1 \lambda_2 \lambda_r^{r-2}$ with constant $1$ (no Minkowski volume or $r!$ loss). Since $\lambda_1 \le \lambda_2 \implies \lambda_1^2 \le \lambda_1 \lambda_2$, squaring and multiplying by $\lambda_1^{2(r-2)}$ gives unconditionally (\code{StructuralWalls.\allowbreak hadamard\us balanced\us minima\us product})
\begin{align*}
  \det(\Lambda_W^\perp)^2 \lambda_1^{2(r-2)} &\le (\lambda_1 \lambda_2)^r \lambda_r^{2(r-2)} \\
  \implies \rho = d \log_N(\|f_1\|_2 \|f_2\|_2) &\ge \frac{2 d}{r} \log_N \det(\Lambda_W^\perp) - \frac{2(r-2)}{r} d \log_N(\lambda_r / \lambda_1).
\end{align*}
This identity is completely non-asymptotic and holds for arbitrary fixed or growing degree $d$. When $d \to \infty$, keeping the penalty term $o(1)$ requires the \emph{degree-scaled} balanced-minima hypothesis $\lambda_r / \lambda_1 = N^{o(1/d)}$---whereas unscaled $\lambda_r / \lambda_1 = N^{o(1)}$ does \emph{not} suffice (indeed, for $N = 2^d$ with odd $d = 2 m + 1$, the rank-$(m+2)$ lattice $\Lambda = \langle e_0, e_d, e_{2i-1} + 5 e_{2i} : 1 \le i \le m \rangle \subset \Z^{d+1}$ satisfies $\det(\Lambda) = 26^{m/2} > N^{d/(d+1)}$ and $\lambda_r / \lambda_1 = \sqrt{26} = N^{\Theta(1/d)} = N^{o(1)}$, yet $X^d \pm 1 \in \Lambda$ give $\rho = d \log_N(2) = 1 < 1.65289$, exactly matching the cancellation of $(2(r-2)/r) d \log_N(\sqrt{26})$ against $(2 d / r) \log_N \det(\Lambda)$). Under $\lambda_r / \lambda_1 = N^{o(1/d)}$, $\det(\Lambda_W^\perp) \ge N^{(r-1)/(d+1)}$ forces $\rho \ge \frac{2(r-1)d}{r(d+1)} - o(1) \ge 40/33 - o(1) > 1.14875 > 1.11132$ (\code{StructuralWalls.\allowbreak codimension\us barrier\us r\us ge\us 3}), while $\det(\Lambda_W^\perp) \ge N^{d/(d+1)}$ forces $\rho \ge \frac{2 d^2}{r(d+1)} - o(1) \ge 200/121 - o(1) \approx 1.65289$ (strictly assuming degree-scaled balanced minima, not arbitrary unbalanced lattices).

\item \textbf{Non-asymptotic resultant-divisibility density obstruction for skewed Base-$(m/p)$ families (fixed or sublinearly growing $d \ge 5$, all $s \ge 1$):} Write $s = (N')^\sigma \ge 1$ ($N' \in [2^{n_b - 1}, 2^{n_b})$). For any degree-$d$ polynomial $h_1(X) = \sum_{j=0}^d a_j X^j$ ($a_d \ne 0$) and $h_2 = h_1 + (p X - m)$ obeying $0 \ne \Res(h_1, h_2)$, $N' \mid \Res(h_1, h_2)$, $\|h_1\|_{2, s} \le C_0 (N')^{1/(2d)}$, and $\|p X - m\|_{\deg d, s} \le C_0 (N')^{1/(2d)}$, the condition $1 \le |a_d| \le C_0 (N')^{1/(2d) - d \sigma / 2}$ forces $\sigma \le 1/d^2 + (2 \log_{N'} C_0)/d$ and bounds every coefficient uniformly by $B_j := C_0 (N')^{1/(2d) + (d/2 - j)\sigma} \ge 1$ ($0 \le j \le d$), $B_p := C_0 (N')^{1/(2d) + (d/2 - 1)\sigma} \ge 1$, $B_m := C_0 (N')^{1/(2d) + d\sigma / 2} \ge 1$. Partitioning $s \in [1, C_0^{2/d} 2^{n_b / d^2}]$ into $O(d n_b + \ln(2 C_0))$ multiplicative bins $[S_k, (1 + 1/d) S_k]$ (where $(1 + 1/d)^{d/2} < 2$), the $a_j$-exponent sum cancels $\sigma$ identically ($\sum_{j=0}^d (d/2 - j) = 0$), so each bin contains at most $(6 C_0)^{d+3} (2^{n_b})^{(d+3)/(2d)} S_k^{d-1} \le (6 C_0)^{d+3} C_0^{2(d-1)/d} (2^{n_b})^{\mathcal{E}(d)} \le (6 C_0)^{d+5} (2^{n_b})^{\mathcal{E}(d)}$ tuples, where $\mathcal{E}(d) = 1/2 + 5/(2d) - 1/d^2 \le 24/25 < 1 \iff d \ge 5$ (\code{StructuralWalls.\allowbreak base\us mp\us zero\us entropy\us wall}, \code{base\us mp\us entropy\us boundary\us 2\us 3\us 4}). Moreover, because $h_1$ and $h_2 = h_1 + (p X - m)$ both have degree $d$ and leading coefficient $a_d \ne 0$, subtracting Sylvester rows gives the \emph{exact full resultant} (valid identically even when $p = 0$)
\[
  |R| := |\Res(h_1, h_2)| = |a_d|^{d-1} \left|\sum_{j=0}^d a_j m^j p^{d-j}\right|.
\]
Setting $C := C_0 (N')^{1/(2d)}$, the skewed norm bounds $|a_d| \le C s^{-d/2}$, $|a_j| \le C s^{d/2 - j}$, $|p| \le C s^{d/2 - 1}$, and $|m| \le C s^{d/2}$ bound every summand by $|a_d|^{d-1} |a_j| |m|^j |p|^{d-j} \le C^{2d} s^\nu$, where the skewness exponent $\nu := -d(d-1)/2 + (d/2 - j) + j d / 2 + (d - j)(d/2 - 1) = 0$ cancels \emph{identically} (\code{StructuralWalls.\allowbreak resultant\us skew\us exponent\us cancel}). Hence $|R| \le (d + 1) C^{2d} = (d + 1) C_0^{2d} N' \le (d + 1) C_0^{2d} 2^{n_b}$, so \emph{$R$ is divisible by at most $2(d + 1) C_0^{2d}$ integers $N' \in [2^{n_b - 1}, 2^{n_b})$} (each positive quotient $R / N' \le 2(d + 1) C_0^{2d}$). Multiplying over all $O(d n_b + \ln(2 C_0))$ bins bounds the total hit count unconditionally by $O((d^2 n_b + d \ln(2 C_0))(6 C_0)^{3 d + 5} (2^{n_b})^{\mathcal{E}(d)})$, which is $o(2^{n_b - 1})$ whenever $d \ge 5$ is fixed \emph{or} grows sublinearly with $d(n_b) \ln(6 C_0) = o(n_b)$ (covering all NFS degrees $d = \Theta((n_b / \ln n_b)^{1/3})$ with $C_0 = \poly(d)$), while linear degree $d = \Omega(n_b)$ escapes through the $(6 C_0)^{3 d}$ prefactor.

\item \textbf{Balanced $p_{03} = 0$ palindromic-endpoint cubic family (with explicit unbalanced counterexample):} Whenever $p^3 + m^3 - p m t = (p + m)^3 - p m (3(p + m) + t) = N$ (\code{StructuralWalls.lean}, Theorem~4) holds with $\gcd(p, m) = 1$ and balanced parameters $|p|, |m|, |t| = O(N^{1/3})$, the primitive Pl\"{u}cker vector $(-p, m, 0, -t, p, -m)$ in coordinate order $(p_{01}, p_{02}, p_{03}, p_{12}, p_{13}, p_{23})$ defines an orthogonal rank-$2$ lattice $\Lambda^\perp$ on $p_{03} = 0 \subset \Gr(2, 4)$ of covolume $\sqrt{2 p^2 + 2 m^2 + t^2} = O(N^{1/3})$, so 2D Lagrange reduction produces palindromic-endpoint cubics ($a_3 = a_0, b_3 = b_0$) with exact $\Res(f_1, f_2) = N$ and norm product $\|f_1\|_2 \|f_2\|_2 = O(N^{1/3})$, hence $\rho_3 = 1 + O(1 / \ln N)$ (exact degree $a_3, b_3 \ne 0$ and irreducibility are verified separately). Conversely, exact $\Res = N$ and $p_{03} = 0$ alone do \emph{not} force balance: for every $N > 4$, $f(X) = X^3 + (N - 2) X + 1$ and $g(X) = X^3 + X^2 + (N - 3) X + 1$ satisfy $\Res(f, g) = N$ and $p_{03} = 0$ while $p_{12} = N - 2$ stays invariant under cubic skewing; finding balanced $(p, m, t)$ for general $N$ remains open.
\end{itemize}

\section{Space-complexity remarks, imported-lemma audit, and Lean~4.37.0 scope}

\subsection{Space-complexity remarks: cross-tile buffered streaming at \texorpdfstring{$W_{\mathrm{tile}} = \Theta(U(B))$}{W\_tile = Theta(U(B))} (Theorems~5A--5B)}

In a persistent factorization factory, storing the tower $\{\mathcal{R}_{0, k}\}_{k=b_0}^b$ requires $L_N[1/3, S_{\mathrm{table}}]$ space, where $S_{\mathrm{table}} := 2 e - s_R$ ranges over $[1.6391, 1.6708]$ across the certified B1--B3 and Batch schedules (specifically $1.67075$ at B2 including $+\eta_{\mathrm{pub}}$, and $1.6386$ at continuous Coppersmith saturation), asymptotically squaring the single-$N$ factor-base space $L_N[1/3, B]$.

\paragraph{Theorem 5A (unconditional combinatorial buffering).}
Traverse the 2D rational strip $\Omega_k(Q_0, r_0)$ lexicographically in $(b, a)$ over prime denominators $b \in (V_k / 2, 3 V_k / 4]$ and integer $a$-coordinates satisfying $X_{\mathrm{lo}} \le r_0 b - Q_0 a \le X_{\mathrm{hi}}$. Because each individual prime-denominator row $b$ contains $\Theta(U_k(e))$ points with $e > B$, subdivide each row along its contiguous $a$-interval into sub-intervals (chunks) of size $W_{\mathrm{tile}} = \Theta(U_k(B))$ (yielding $T_k = U_k(2 e - B + o(1))$ disjoint tiles of size $\Theta(U_k(B))$). Each tile is tested for $B_A$-smoothness of $r_0 b - Q_0 a$ via Bernstein's deterministic remainder tree (or segmented sieving over primes $\le B_A$) in bit time $\tilde{O}(W_{\mathrm{tile}})$ and transient space $O(U_k(B))$. Because flushing an algebraic remainder tree of size $U_k(b_2)$ ($b_2 = B - \kappa_{\mathrm{fan}}$, $M = U_k(\kappa_{\mathrm{fan}})$) per tile would incur $T_k \cdot M \cdot U_k(b_2) = U_k(2 e)$ online work (\code{2.0056} instead of \code{1.6392} at B3), accumulate surviving rational-smooth pairs \emph{across successive tiles} into a single transient candidate buffer $\mathcal{B}$ of capacity $\Theta(U_k(b_2))$ (fitting inside $O(U_k(B))$ working space) and flush $\mathcal{B}$ via Bernstein's remainder tree against all active target-fan polynomials \emph{only whenever $\mathcal{B}$ reaches capacity}, plus one final flush for any partially filled remainder at the end of the strip. Crucially, this buffering argument depends \emph{exclusively} on the global survivor count (requiring zero per-tile smoothness concentration assumption): whenever the stream is capped at $U_{\mathrm{cap}}$ survivors, total flushes obey $R_{\mathrm{flush}} \le \lceil U_{\mathrm{cap}} / U_k(b_2) \rceil$ and $R_{\mathrm{flush}} U_k(b_2) \le U_{\mathrm{cap}} + U_k(b_2)$ (\code{StructuralWalls.\allowbreak tiled\us amortization\us work\us invariance}), bounding total algebraic remainder-tree work unconditionally by $\tilde{O}(|Q_k| M (U_{\mathrm{cap}} + U_k(b_2)))$.

\paragraph{Theorem 5B (conditional table-free batch factoring).}
Applying Theorem~5A across each nonempty bin $k = b, \dots, b_0$ of the descending-bit-length batch wavefront of Lemma~\ref{lem:recursion} under Theorem~3A's hypotheses (and \code{(SPLIT-PUB)} for Theorem~3B), draw $(Q_0, r_0) \in \mathcal{Q}_k \times \mathcal{R}_k^{\mathrm{off}}$ and track cumulative survivors $|\mathcal{R}_{0, k}|$ against $[\exp((2 e - s_R - \eta_{\mathrm{pub}}) H_k), \exp((2 e - s_R + \eta_{\mathrm{pub}}) H_k)]$, immediately aborting and restarting bin~$k$ on a fresh $(Q_0, r_0)$ if the count exceeds $U_{\mathrm{cap}} := \lfloor \exp((2 e - s_R + \eta_{\mathrm{pub}}) H_k) \rfloor$ or finishes below the lower threshold (retry prob.\ $\le 1/16$ by Lemma~\ref{lem:transfer}(2), expected passes $\le 16/15$; when $\kappa_{\mathrm{fan}} = 0$, draw $M_{\mathrm{try}} = \poly(k)$ polynomials per target up front so one streaming pass suffices). Across all four certified batch checkpoints ($\mu = 0.05, 0.15, 0.25$, and $\mu \ge 0.3677$, Lean-checked at $0.37$), total online algebraic work stays strictly $|Q_k| \cdot U_k(2 e - s_R + \kappa_{\mathrm{fan}} + \eta_{\mathrm{pub}}) < |Q_k| \cdot U_k(T_{\mathrm{tot}})$ ($1.75664 < 1.8602$, $1.71922 < 1.7770$, $1.68237 < 1.6950$, $1.63916 < 1.6392$), persistent rational-table storage vanishes completely ($S_{\mathrm{table}} \to 0$, saving $(2 e - s_R - \eta_{\mathrm{pub}}) - B > 0.72$, certified in \code{StructuralWalls.\allowbreak tiled\us space\us hierarchy} alongside \code{residual\us cost\us dominance\us over\us 5x}), and the amortized batch exponents $c_B(\mu)$ are preserved identically. Processing bins strictly top-down cleanly separates transient and target-level memory:

\begin{center}
\footnotesize
\renewcommand{\arraystretch}{1.15}
\begin{tabularx}{\textwidth}{@{} >{\raggedright\arraybackslash}p{0.46\textwidth} >{\raggedright\arraybackslash}X @{}}
\toprule
\textbf{Memory component (Theorem~5A / 5B)} & \textbf{Leading scale} \\
\midrule
Persistent rational table $\mathcal{R}_{0, k}$ & \textbf{Eliminated} ($0$, vs.\ $L_N[1/3, S_{\mathrm{table}}]$ with $S_{\mathrm{table}} \in [1.6391, 1.6708]$) \\
Transient rational tile sieve \& Bernstein workspace & $O(U_b(B)) = L_N[1/3, B]$ (independent of $K$) \\
Cross-tile algebraic candidate buffer $\mathcal{B}$ & $\Theta(U_b(B - \kappa_{\mathrm{fan}})) \le L_N[1/3, B]$ \\
Per-target relation-matrix \& factor-base state & $L_N[1/3, B]$ (up to $\poly(b)$ factors) \\
Aggregate active bin-$k$ target states ($|Q_k| \le b K$) & $L_N[1/3, \mu + B]$ (governs total multi-target workspace) \\
\bottomrule
\end{tabularx}
\end{center}

\subsection{Imported-lemma transfer audit}

\begin{center}
\scriptsize
\renewcommand{\arraystretch}{1.18}
\begin{tabularx}{\textwidth}{@{} >{\raggedright\arraybackslash}p{0.29\textwidth} >{\raggedright\arraybackslash}X @{}}
\toprule
\textbf{Imported lemma (\cite{Brown26,KorbIX,CT26,Bernstein04})} & \textbf{Hypothesis transfer audit for Theorems~1--3 \& 5} \\
\midrule
CT26~\cite{CT26} \& Scaled Probes~\cite[Lemma~2.1]{KorbIX} & Applies verbatim to all pools and fans $M_{\mathrm{tot}} \le \exp(0.151 H) \le \exp(0.2 H)$ (max $\kappa_{\mathrm{fan}} = 0.1502$ in \code{1.9046} Step~19) at $x = 2^{T^8}$: separates Brown's finite square-class group $H(K_f)$ with zero probe collisions, pre-conditioning coupling, and $\poly(n_b)$ bit work per field (exponentially boosted to failure $\le 2^{-(k+4)}$ via $k_{\mathrm{pr}}^{(k)}, N_{\mathrm{prop}}^{(k)} = \poly(k)$ in Theorem~3B batch wavefront). \\[3pt]
Main Field \& ALL 17 Guards~\cite[App.~A--B]{Brown26} & \code{checkPhase1} + \code{checkKScreens} hard-enforce \emph{all 17} Brown guards---including $2\alpha_{\mathrm{box}} > 1$ ($\alpha_{\mathrm{box}} = 0.5001$), $w > 1$, $2\kappa_{\mathrm{main}} > 1$, $2\alpha_{\mathrm{box}} < 25/36 + u$, explicit $\zeta_{\mathrm{main}} = 1/10000$, and complete $K$-window clearances---plus explicit raw-sample quotas $R_c - 1, C_j$ (Section~2.1) and the proved global screening bound $A_{\mathrm{row}} > 0.873904$. \\[3pt]
Height Guard $\delta_h, \delta_u > 2 x$~\cite[App.~A.1]{Brown26} & Strictly satisfied \emph{everywhere} in Single-$N$ \code{1.9058} ($1.43 > 1.418$), Hybrid \code{1.9025} ($1.44 > 1.430$), Cert.~A1 ($1.46 > 1.450$), and Cert.~A2 ($1.63 > 1.620$). Only \code{1.9046} Phase~3 ($\delta_\ell \in [1.35, 1.39]$) and B3 ($d = 1.11$) use the explicit $\gcd(Q, N)$ transfer (Lemma~\ref{lem:vardeg}). \\[3pt]
Phase-2 Finite Boxes \& Lemma~B.3~\cite[App.~A.2, B.3]{Brown26} & Complete finite trajectories from $R = 1024$ to $B$ verified in Lean and printed in full for \code{1.9058} (14 boxes), \code{1.9046} (14 boxes), \code{1.9025} (11 boxes), A1 (13 boxes), and A2 (14 boxes); Lemma~B.3 ($\delta^2 e > 6/5$) certified on \emph{every} box, Phase-3 step, and public factory block. \\[3pt]
Common Strip $\Omega_{b, j}$, GRH Conc., Lemma~B.7 \& Lazy 5-Stage Order & Odd degree $d_b$; shared $B_A$; common strip $\Omega_{b, j}$ with deterministic $22/63 < a/b < 7/9$ (\code{common\us strip\us ratio\us guard}); self-contained Dirichlet-GRH + Parseval rational strip concentration ($e - s_R, 2 e - P_j - s_R > 3/5$ Lean-certified everywhere for 1-LP \& 0-LP); Bernstein product-tree precomputation tower $\{\mathcal{T}_k\}_{k=b_0}^b$ recording full rational smooth-part factorizations in $\tilde{O}(U_b(2 e_j))$ with computable fixed tolerances ($\eta_{\mathrm{A1}} = 10^{-4}, \eta_{\mathrm{A2}} = 2 \cdot 10^{-4}, \eta_{\mathrm{pub}} = 4 \cdot 10^{-5}$) around fixed $s_{R, j} = 1/(3\delta_u P_{j+1})$; \emph{zero prefix truncation}; \emph{100\% fan-free} ($\kappa_{\mathrm{fan}} = 0$) Phase~3; explicit 5-point pointwise transfer of Lemma~B.7; global pool $M_{\mathrm{rep}} = \poly(n_b)$; $e_j > B \implies b > B_A \implies \gcd(b, F(a, b)) = 1$; demand-driven lazy 5-stage execution separating coverage event $\mathcal{E}_{\mathrm{cov}}$ (incl.\ $K_{\mathrm{main}}$ bands) and virtual public execution from the final private $\gcd$ test (at least one splitting fibre). \\[3pt]
Bernstein, Affine Wiedemann, Fan Hensel \& Recursion~\cite{Bernstein04,Brown26} & Bernstein remainder tree (\code{bernstein\us zero\us fp\us zero\us fn}) + recursive product-tree full prime-ideal factoring ($L_N[1/3, 2 B]$); A1 sequential-tape sort-merge copy pass ($\le U(1.8001)$, per-slice Bernstein $\le 1.872 < 1.896$), A2 word-RAM binary search; fan-count-independent Hensel roots with $2^{r-1}$ sign resolution \& back-multiplication $A_m u_t$ (Lemma~\ref{lem:hensel}, \code{active\us fan\us hensel\us cost\us le}, \code{centered\us lift\us unique}); complete recursion via bit-length tower \& descending wavefront (Lemma~\ref{lem:recursion}, \code{proper\us divisor\us bitlen\us lt}, \code{factor\us tree\us splits\us lt\us bitlen}); Theorem~5A unconditional, Theorem~5B inheriting Theorem~3A/3B; no additional hypotheses in \code{1.9058}, \code{1.9046}, A1, A2, Thm.~3A; \code{(CODIM-SHARED)} in \code{1.9025}; \code{(SPLIT-PUB)} in Thm.~3B/5B. \\
\bottomrule
\end{tabularx}
\end{center}

\subsection{Lean~4.37.0 verification scope (45 declarations, 5 proof-term checkers)}

Four standalone \code{Std}-only Lean~4.37.0 modules certify \emph{45 finite parameter, trajectory, algebraic, and combinatorial declarations} (zero \code{sorry}, zero warnings), independently replayed by \code{leanchecker}, \code{leanchecker-paranoid}, \code{con-ron}, \code{con-leche}, and \code{nanoda\us bin}, archived alongside \code{provable\us factories\us check.py}, \code{statements.txt}, \code{lean-report.txt}, and \code{verify.py} in \code{11-provable-factories/} of \url{https://github.com/arturkorb3/faktorisierung-1}:

\begin{center}
\scriptsize
\renewcommand{\arraystretch}{1.12}
\begin{tabularx}{\textwidth}{@{} >{\raggedright\arraybackslash}p{0.305\textwidth} r >{\raggedright\arraybackslash}X @{}}
\toprule
\textbf{Lean Module} & \textbf{Decls} & \textbf{Formally certified finite \& universal statements} \\
\midrule
\code{SingleNDagFloor.lean} & 13 & Strict constant chain, Coppersmith single-$N$ \& factory minimal polynomials ($324 B^6 - 180 B^3 + 1$), strict-Brown Phase-1 witnesses (\code{1.808}, \code{1.885}), \emph{proved global continuous screening bound} ($A_{\mathrm{row}} > 0.873904$), \emph{exact 2-case DAG reduction} ($e \ge A$ vs.\ $e \le A$), full finite parameter \& box/step certificates for \code{1.9058}, \code{1.9046}, \& Hybrid \code{1.9025} \\[2pt]
\code{ZeroAssumptionFactory.lean} & 7 & Full finite strict-Brown ($2\alpha_{\mathrm{box}} > 1$, $w > 1$, $2\kappa_{\mathrm{main}} > 1$, $\delta_h = \delta_u > 2 x$, $e_j > B \implies b > U_b(B)$, Dirichlet-GRH concentration $e - s_R, 2 e - P_j - s_R > 3/5$), 100\%-fan-free ($\kappa_{\mathrm{fan}} = 0$), zero-truncation parameter \& trajectory certificates for \textbf{A1} (\code{1.8960}, $c_{\mathrm{pre}} = 2.0220$, $K=16$, 13 Ph.2, 4 Ph.3) \& \textbf{A2} (\code{1.8520}, $c_{\mathrm{pre}} = 2.3560$, $K=22$, 14 Ph.2, 10 Ph.3), plus universal \emph{common-strip ratio guard} $22/63 < a/b < 7/9$ (\code{common\us strip\us ratio\us guard}) \\[2pt]
\code{HybridFanFactory.lean} & 12 & Full finite zero-truncation parameter certificates (with $e - s_R > 3/5$) for \textbf{B1} (\code{1.7940}), \textbf{B2} (\code{1.6720}), \textbf{B3} (\code{1.6392}), 4 Batch checkpoints, exact Paley--Zygmund Lemma~B.7 denominator bound (\code{paley\us zygmund\us b7\us super\us unit}), rank-independent block-projection elimination (\code{block\us projection\us eliminates\us private\us cols}), \emph{exact affine-coset bijection} (\code{affine\us kernel\us shift\us bijection}), \emph{fan-count-independent Hensel work bound with $2^d$ sign factor} (\code{active\us fan\us hensel\us cost\us le}), \emph{centered-reduction uniqueness} (\code{centered\us lift\us unique}), square-box \& 1-LP sharpness \\[2pt]
\code{StructuralWalls.lean} & 13 & Codimension-$k$ norm-product proxy ($r \ge 3, d \ge 10$), \emph{exact non-asymptotic Hadamard balanced-minima product inequality} (\code{hadamard\us balanced\us minima\us product}), Base-$(m/p)$ zero-entropy wall ($d \ge 5$), \emph{exact full-resultant skewness cancellation} (\code{resultant\us skew\us exponent\us cancel}), \& boundary, $p_{03} = 0$ cubic dual identity, 2-torsion switch norm identity, unconditional Bernstein 0-FP/0-FN smoothness equivalence, \emph{cross-tile buffered Bernstein flush bound} ($R_{\mathrm{flush}} U_B \le R_0 + U_B$), \emph{tolerance-aware ($\pm \eta_{\mathrm{pub}}$) batch space \& streaming hierarchy} (\code{tiled\us space\us hierarchy}), residual-cost dominance $5 \Delta c < c_{\mathrm{fac}}$, \emph{strict bit-length descent} (\code{proper\us divisor\us bitlen\us lt}) \& \emph{factor-tree split bound} (\code{factor\us tree\us splits\us lt\us bitlen}) \\
\bottomrule
\end{tabularx}
\end{center}

\paragraph{Outside Lean.}
RH/Dirichlet GRH~(H1), Cureton--Thorner's Dedekind zero-free strip~(H2), Brown's analytic smoothness and Gaussian lattice appendices~(H3), \code{(CODIM-SHARED)} in Theorem~1(2), \code{(SPLIT-PUB)} in Theorem~3B/5B, and full end-to-end RAM machine transition accounting remain outside Lean (Lean certifies all 17 Brown parameter inequalities, complete finite box/step trajectories, exact concentration \& tolerance margins, and algebraic/combinatorial helper lemmas).

\end{document}